\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,titlesec,tikz}
\usepackage[left=25mm,right=25mm,top=25mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage[hyphens]{url}
\usepackage{xcolor,hyperref}
\definecolor{ink}{HTML}{163653}
\definecolor{accent}{HTML}{006B68}
\definecolor{rust}{HTML}{A0442C}
\hypersetup{hidelinks,pdftitle={Dyadic Singularities in Distance Maximization under Separation Constraints},pdfauthor={Runxuan Ma}}
\titleformat{\section}{\Large\bfseries}{\thesection}{.6em}{}
\titleformat{\subsection}{\large\bfseries}{\thesubsection}{.6em}{}
\titleformat{\subsubsection}{\normalsize\bfseries}{\thesubsubsection}{.55em}{}
\newtheoremstyle{geo}{7pt}{6pt}{\normalfont}{}{\bfseries}{.}{.5em}{}
\theoremstyle{geo}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\argmax}{\operatorname*{arg\,max}}

\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\allowdisplaybreaks[2]
\begin{document}
\begin{center}
{\LARGE\bfseries Dyadic Singularities in Distance Maximization under Separation Constraints\par}
\medskip
{\large Runxuan Ma}\\[3pt]
Sydney, Australia \quad Correspondence to \href{mailto:1817671010@qq.com}{1817671010@qq.com}
\end{center}
\begin{abstract}
We study the maximum sum of pairwise Euclidean distances among points in a polytope as their prescribed minimum separation increases. At a positive interior separation the maximum may jump. After the jump is subtracted, the loss either vanishes locally or has leading term $a h^{2^{-k}}$ for an increment $h$, a positive coefficient $a$ and a nonnegative integer $k$. We determine the exponent by successive linear tests on the contacts. These tests distinguish configurations containing a rigid core from configurations at which the minimum distance can increase. In the latter case the number of deletion rounds gives the exact power governing the largest attainable increase in a small ball. Every local maximum of the distance sum at positive separation has a linear growth bound for the loss. This converts the opening estimate into a selection rule among maximizers on the right limit set. A finite optimization problem gives the leading coefficient, which we compute in three examples. In the unit square with two through nine sites the selected depth never exceeds one. For every dimension $d\ge2$ we construct a polytope and $d+1$ points attaining the extremal depth $d$ on a unique globally optimal branch.
\end{abstract}
\par

\section{The maximum and its two traces}\label{sec:traces}
Three points in a trapezoid already exhibit a fourth root. In the trapezoid with vertices $(0,0),(1,0),(1/2,1),(0,1)$, the unique maximizing set at separation one consists of the three vertices with integer coordinates. Increase the separation to $1+h$. The point at the origin rises by $a=\sqrt{2h+h^2}$ and the upper point moves to the right by $\sqrt{2a}$. The loss in perimeter is
\[
 2^{1/4}h^{1/4}+O(h^{1/2}).
\]
Proposition~\ref{p:trap} proves that these motions give the global maximum for all sufficiently small positive $h$. Why do two successive square roots occur, and which powers can appear for an arbitrary polytope?

Let $P\subset\R^d$ be a full-dimensional compact convex polytope, $d\ge2$, with $f$ facets and $v(P)$ vertices. For $n\ge2$ and an ordered $X\in P^n$ set
\[
 \delta(X)=\min_{i<j}\|x_i-x_j\|,\qquad
 S(X)=\sum_{i<j}\|x_i-x_j\|,\qquad T=\max_{X\in P^n}\delta(X).
\]
Write $K_t=\{\delta\ge t\}$ in $P^n$, $F(t)=\max_{K_t} S$ and $M_t=\argmax_{K_t} S$. Allow repetitions at $t=0$. Write $F_n$ for the unit square. When counting equivalence classes we divide by the finite group of isometries of $P$ and permutations of labels. Homology always refers to labelled configurations unless explicitly specified.

\paragraph{Main results.}
Call $K_s^+=\cl\{\delta>s\}$ the right limit set. At $0<s<T$, a jump occurs precisely when every maximizer has a rigid core (Theorem~\ref{t:component} and \eqref{eq:jump}). To find the loss after the jump, maximize $S$ on $K_s^+$. A winner with slack gives a plateau. Otherwise the least contact deletion depth $k_*$ among these winners gives
\[
 F(s+)-F(s+h)\sim a h^{2^{-k_*}} .
\]
Theorems~\ref{t:opening}, \ref{t:right} and~\ref{t:jets} give the opening estimate, selection rule and attained coefficient. Each deletion disconnects at least one pair of labels. This bounds the depth by $n-1$, and Theorem~\ref{t:family} attains the bound with dimension $n-1$ for every $n\ge3$. Section~\ref{sec:workedjets} solves the coefficient problem in three examples. For the fixed unit square, Corollary~\ref{c:squaredepth} identifies all twelve depth-one transitions through nine sites.

\begin{proposition}[Compactness and semialgebraic consequences]\label{p:standard}
The feasible interval is $[0,T]$. The function $F$ is nonincreasing, upper semicontinuous and left continuous on $(0,T]$, and continuous at zero. Put
\[
 K_s^+=\cl\{\delta>s\},\qquad
 F(s+)=\max_{K_s^+} S,\qquad M_s^+=\argmax_{K_s^+} S \quad(0\le s<T).
\]
This formula gives the actual right limit, and
\begin{equation}\label{eq:jump}
 F(s)>F(s+) \quad\Longleftrightarrow\quad M_s\cap K_s^+=\varnothing.
\end{equation}
The graphs of the value and the two optimizer correspondences are semialgebraic. A finite partition into points and open intervals makes $F$ Nash on each interval. Its bounded one-sided germs have convergent Puiseux expansions. With real algebraic input the partition can be chosen algebraic. At algebraic parameters the finite limiting values and leading coefficients are algebraic.
\end{proposition}
\begin{proof}
Compactness, nesting and $\bigcap_{t<s}K_t=K_s$ give the left limit by taking limits of maximizers. To the right take the supremum over $\bigcup_{t>s}K_t$ and then its closure. At zero the strict superlevel is dense. Indeed, take the segment from any tuple to a fixed tuple of distinct sites. Each pair can coincide at most once along the segment. Equation \eqref{eq:jump} follows by attainment on a compact set. To express the graphs by first-order formulae, introduce one nonnegative length variable per pair, square its defining equality, and quantify over competitors. Closure can also be written with real quantifiers. Apply quantifier elimination, one-dimensional Nash decomposition and the Puiseux theorem \cite{BCR}. The \hyperref[app:real]{appendix} gives the argument used in the formal proof. See also M.~Coste, \href{https://perso.univ-rennes1.fr/michel.coste/polyens/RASroot.pdf}{\emph{Real Algebraic Sets}} (lecture notes, 2005, Chap.~1). Over the real algebraic field the same construction works over that field. The finite partition may be refined by simultaneous Hardt triviality \cite{Hardt} for the feasible and optimizing families. Triviality over an open interval describes its fibres. It does not specify the maps at its endpoints.
\end{proof}

This is the compact parametric maximum argument underlying Berge's theorem \cite{Berge}. Lower semicontinuity of the entire feasible correspondence from the right can fail. A formula for a graph in the real field does not imply expressibility by radicals. The next results use the signs of the quadratic contact constraints and the particular objective.

\subsection{The question left by earlier work}
The problem has two different objectives. Jamming concerns improvement of the minimum distance, whereas optimization here concerns improvement of the total distance at a prescribed minimum. A jammed component can lose the score comparison. Even at an unjammed configuration, maximizing the minimum may require motions of quite different orders.

\paragraph{Packing and rigidity.}
Connelly's canonical push and the proof of his Theorem~9.1 \cite{Co} already separate vertices with unequal velocities, use an extreme moving vertex and repeat on the remaining packing. His later rigid-spine formulation \cite{Spine} and the linear programming tests of Donev et al.\ \cite{Donev} explain the qualitative obstruction. The second-order strut equation in Connelly and Whiteley \cite{CW} contains the transverse quadratic term. Iterative universal rigidity \cite{CG} uses a sequence of stress restrictions for a different realization problem. The min-type Morse framework \cite{BBK} and Hinow's study of critical packings \cite{Hi} describe the geometry of hard-ball clearance. We use these results as context. In particular, a list of jammed packings is not an exhaustive search over maxima of the total distance.

\paragraph{Convex error bounds.}
For a feasible system $f_i\le0$ with solution set $Z$, write $R(x)=\max_i[f_i(x)]_+$. A local error bound controls $\dist(x,Z)$ by $C R(x)^\alpha$ near a solution. Hoffman \cite{Ho} gives exponent one for linear inequalities. For convex quadratics, Wang and Pang \cite[Theorem~3.1]{WP} bound the distance globally by $C(R+R^{2^{-\widehat v}})$, where their degree of singularity counts nonlinear inequalities in a subsystem. For linear matrix inequalities, Sturm \cite{Sturm} obtains reciprocal powers of two via facial reduction. See also \cite{SWW}.

For convex polynomials of degree at most $p$ in $N$ variables, Borwein, Li and Yao \cite[Theorem~3.3]{BLY} separate the rows tight throughout $Z$ from the others. The former enter their local estimate with exponent
\[
 \max\left\{\frac{2}{(2p-1)^N+1},\,
 \frac{1}{\binom{N-1}{\lfloor(N-1)/2\rfloor}p^N}\right\},
\]
and the latter enter linearly. Their Example~3.1 gives the obstruction $\alpha\le p^{-N}$ for even $p$: take $x_1^p$ and $x_i^p-x_{i-1}$ along $(t^{p^{N-1}},\ldots,t^p,t)$. Yi, Li and Pong \cite[Theorem~4.3 and Example~4.1]{YLP} close the gap raised in \cite[Remark~3.5]{BLY}. For $m$ nonconstant convex polynomials they obtain $p^{-s_{\rm Y}}$ with $s_{\rm Y}\le\min(N,v)$ and $v\le m$. Here $v$ minimizes the number of nonempty singular blocks in an ordered decomposition, and $s_{\rm Y}$ minimizes the number of positive dimension losses. Their $v$ differs from $\widehat v$ \cite[Definition~3.3 and the discussion following it]{YLP}.

Power chains also occur for polynomial equations \cite[Example~3.2]{LMP}, with the quadratic case credited there to Luo and Pang \cite{LP}. Parametric polynomial estimates \cite{LMNP} and tangency exponents \cite{Pham} address related questions of stability and sharp growth. In our problem the squared contact functions are convex but their \emph{superlevel} sets impose separation. Section~\ref{sec:chain} identifies a family for which reversing the inequalities gives an exact convex error modulus, including its constant.

\paragraph{Higher-order rigidity.}
Tarnai's chain of $M$ hinged units has mechanism order $2^M-1$ in his convention \cite{Ta}, as described by Tarnai and Lengyel \cite[p.~594, Fig.~3]{TL}. For three units the elongation first occurs at order eight, the rigidity order recorded for Leonardo-3 in \cite[Fig.~4]{GHT}. Nawratil \cite[Definitions~3--4 and Example~5]{Naw} studies this family through intersection multiplicity. Gortler, Holmes-Cerfon and Theran \cite[Theorem~4.1 and Definition~4.2]{GHT} define the rigidity order of a rigid framework as half the tight growth order of a stiff-bar energy. It equals the maximum of $(b+1)/j$ over their $(j,b)$-flexes. Li, Santangelo and Holmes-Cerfon \cite[Theorems~3.5 and~5.4]{LSH} relate constrained extrema of one edge length to prestress stability and give a third-order criterion from cubic variation under their isostatic and constraint independence hypotheses. He and Robertz \cite{HR} treat polyhedral surfaces, including a third-order test for a one-dimensional infinitesimal flex space. In Section~\ref{sec:powers} we compare equality measurements and unilateral opening at the very same tuple.

\paragraph{From contact motions to the optimal value.}
The distinction that drives the proof is between two ways a contact can have zero first variation. Its endpoints may have equal velocities for every admissible motion, or they may move transversely relative to one another. In the latter case the squared distance gains a positive quadratic term. We keep the former pairs and repeat the test. A construction at successive scales and a matching bound for arbitrary feasible displacements then give the same power. The sharpness of the objective is what lets this geometric power determine the loss of the globally optimal value.

\section{Sharp maxima and finite analytic branches}\label{sec:sharp}
Fix $s>0$ and $X\in K_s$. Write $E$ for the active pairs and $W$ for active point--facet incidences. Let $\nu_f$ be an inward unit normal. For $e=ij\in E$ and $w=if\in W$ put
\[
 D_e z=z_i-z_j,\qquad A_e z=\frac{x_i-x_j}{s}\cdot D_e z,\qquad
 Q_e(z)=\frac{\|D_e z\|^2}{2s},\qquad B_w z=\nu_f\cdot z_i.
\]
For $s+h>0$, the exact condition on an active pair at $X+z$ is
\begin{equation}\label{eq:quad}
 A_e z+Q_e(z)\ \ge\ h+h^2/(2s).
\end{equation}
The contingent cone is exactly $C(E,W)=\{z:A_Ez\ge0,\ B_Wz\ge0\}$. Necessity follows from secants. Every vector in this cone generates a short feasible straight segment at fixed $s$, by \eqref{eq:quad}. An empty family of rows imposes no condition.

\begin{theorem}[Sharpness and finiteness]\label{t:sharp}
For $g=\nabla S(X)$ the following conditions are equivalent.
\begin{enumerate}\tightlist
\item $X$ locally maximizes $S$ on $K_s$.
\item $g\cdot z<0$ for all $0\ne z\in C(E,W)$.
\item In a neighbourhood of $X$ on $K_s$, $S(X)-S(Y)\ge c\|Y-X\|$ for some $c>0$.
\end{enumerate}
All local maxima have $dn$ independent active rows. Their number at any fixed positive $s$ is bounded by
\[
 2^{dn}\binom{nf+\binom n2}{dn}.
\]
In particular $F(s)-S(Y)\ge c_s\dist(Y,M_s)$ on $K_s$ for some $c_s>0$.
\end{theorem}
\begin{proof}
A nonzero feasible common translation is impossible at a local maximum. Move just a point farthest in that direction. Every incident distance strictly increases, and the walls permit the motion. When $n\ge3$ a collinear configuration is also impossible. At a point interior to the segment of extremes every active wall is parallel to the line. Project a vector toward an interior point off that line onto its orthogonal complement. This motion respects the walls and strictly increases all incident distances.

For $z\in C(E,W)$ convexity along the feasible segment gives $g\cdot z\le0$. If it is zero the score must be constant along the segment. The sum of the nonnegative second derivatives vanishes, so each $D_{ij}z$ is parallel to $x_i-x_j$, now for all pairs. On a noncollinear triangle add the three vector differences to see that the three scale factors agree. Comparing any other point with two independent directions to this triangle gives $z_i=a x_i+b$ for all $i$. For two points the same representation follows from the single parallelism. Since $g\cdot z=aS(X)$ we get a common translation and hence $z=0$. This proves the strict inequality. Conversely if the linear loss estimate fails, normalized secants give a nonzero vector in the cone with nonnegative score derivative. The remaining implication is immediate.

A common kernel vector of all active rows would lie in the cone with both signs. Thus some $dn$ rows are independent. Use their wall equations and squared contact equations. Each solution with this nonsingular Jacobian is an isolated complex zero, so the isolated-point B\'ezout bound gives at most $2^{dn}$ per choice \cite{CLO}. Compactness away from the finitely many global optima proves the last assertion.
\end{proof}

\paragraph{A real proof of the counting step.}
Here is the argument used in the formalization. Let $f_1,\ldots,f_m$ have degree at most two on $\R^m$. Choose any $N$ distinct regular common zeros. For small positive $\tau$ the system
\[
                 f_i(z)=\tau z_i^2 \qquad(1\le i\le m)
\]
has at least $N$ distinct real solutions. Indeed the map $(\tau,z)\mapsto(\tau,f(z)-\tau(z_i^2)_i)$ is locally open at each chosen zero with $\tau=0$. Use disjoint neighbourhoods.

On the space of polynomials of degree at most $N$ choose a linear operator $B$ as follows. Send a square-free monomial to zero. In every other monomial select a repeated factor $z_i^2$ and replace it by $f_i(z)$. This preserves the degree bound. On the perturbed solutions, evaluations of $(\tau I-B)p$ lie in the span of square-free evaluations. Choose $\tau$ outside the finite real spectrum of $B$. All evaluations then belong to this span of dimension at most $2^m$. On any $N$ distinct points, products of $N-1$ affine factors interpolate the coordinate vectors of $\R^N$. Thus $N\le 2^m$. This proof allows arbitrary singular zeros elsewhere. The Lean implementation takes a linear section of the monomial replacement relation, avoiding a choice of monomial basis for polynomial functions.

\begin{corollary}[Envelope and curvature]\label{c:curve}
On $(0,T]$ there are finitely many Nash graphs of local maximizers on a finite interval partition, with isolated parameter fibres included separately. The graph of $F$ is their upper envelope. On a smooth piece of the partition with fixed active sets, a branch of global maximizers is either a constant vertex tuple or has strictly decreasing, strictly convex score there. In particular $F$ is strictly decreasing on $(0,T]$ if $n>v(P)$.
\end{corollary}
\begin{proof}
The local condition is semialgebraic. Order each finite fibre lexicographically and decompose the selections. Refine so the active sets are constant. Nonsingular active subsystems also give local analytic equations by the implicit function theorem. Without contacts the strict cone test forces every point to be a vertex, since a nonvertex has a two-sided wall direction. With contacts, write $V=X'(t)$. We have $A_eV=1$ and $B_wV=0$. Thus $F'=g\cdot V<0$. The tangent line $X(t)+hV$ is feasible at $t+h$ for both small signs of $h$ by the supporting plane of the norm. Comparing scores to second order gives
\[
 F''(t)\ \ge\ \sum_{i<j}\frac{\|\Pi_{(x_i-x_j)^\perp}(V_i-V_j)\|^2}{\|x_i-x_j\|}>0 .
\]
Indeed equality to zero on the right would give a homothety with scale derivative $1/t$ by the parallelism argument, and hence a positive score derivative. Finally if $F$ had equal values at two distinct positive parameters, an optimizer at the larger one would have slack at the smaller, forcing a vertex tuple.
\end{proof}

Strict convexity applies inside a smooth piece. The sign of the change in slope at a junction needs a separate argument. The sharpness terminology follows the linear growth condition in optimization \cite{BF}. Here it is a conclusion, including at singular packings.

\section{Stress, fixed labels and disappearing components}\label{sec:core}
\subsection{The hard-sphere normalization}
In the unit cube the change of variables for hard balls of radius $\rho$ is
\[
 t=\frac{2\rho}{1-2\rho},\qquad \rho=\frac{t}{2(1+t)},\qquad
 y_i=\rho\mathbf1+(1-2\rho)x_i.
\]
This is a continuous fibrewise homeomorphism with continuous inverse. Accessibility from larger parameter values is preserved. For $\rho_1<\rho_2$ even the inclusions correspond up to homotopy. On the higher-separation fibre interpolate the maps using all intermediate radii. Their images satisfy the constraints at radius $\rho_1$ throughout.

The hard-ball clearance is the minimum of half the intercentre distances and the wall distances. Baryshnikov, Bubenik and Kahle \cite[Corollary 3.4 and Theorems 4.2, 5.1]{BBK} give a regularity test, a necessary balance condition for criticality and the initial regular range $\rho<1/(2n)$ in the cube, or $t<1/(n-1)$. Hinow \cite[Section 2]{Hi} relates local clearance maxima to partial jamming, and strict maxima to full jamming. Connelly's strut theory and rigid-subpacking theorem \cite[Theorems 5.2, 6.1 and 9.1]{Co} are qualitative antecedents of the construction below. Our container for centres is fixed, so there is no obstruction from one ball trapped by shrinking walls. We distinguish a local maximum of $\delta$ from one of $S$.

\begin{lemma}[Stress supports]\label{l:stress}
A balanced stress is a nonzero nonnegative dependence among the active rows $A,B$. It exists precisely when there is no velocity with $Bz\ge0$ and $Az>0$ on all contacts. A fixed positive support determines the separation uniquely among stressed configurations and fixes every supported pair vector. In particular the set of balanced levels is finite, with at most
\[
 \sum_{j=1}^{dn+1}\binom{nf+\binom n2}{j}
\]
members.
\end{lemma}
\begin{proof}
Use the strict alternative, perturbing a proposed velocity slightly toward an interior point to make all wall inequalities strict. This last motion also rules out a wall-only dependence. For two configurations realizing the same positive stress support, write $X$ for the one at the larger spacing $s$ and $Y$ for the other at $s'\le s$. Every supported wall gives $B_w(Y-X)=0$, while on supported pairs
\[
 2s A_e(Y-X)=(s')^2-s^2-\|D_e(Y-X)\|^2.
\]
Summing with the positive weights at $X$ forces $s'=s$ and the asserted equalities. Normalize the stress to unit sum and apply Carath\'eodory's theorem.
\end{proof}
In a square each nontrivial connected stress component must use walls, by testing the dilation $v_i=x_i$ on that component. Summing forces gives opposite wall reactions on at least one axis. With only vertical walls, testing $v_i=(0,x_{i,2})$ makes all supported edges horizontal. A connected set of $k$ such sites spans a straight chain with spacing $1/(k-1)$. If both axes occur, the supported differences and walls fix the component without any translation freedom.

\paragraph{An obstruction test with reversed walls.}
For $E\ne\varnothing$ form the convex minimax problem
\[
 \inf\{\max_{e\in E}\|D_eY\|^2:\ B_w(Y-X)\le0\ \text{for every }w\in W\}.
\]
There is no strict first-order opening if and only if $X$ minimizes this problem. Indeed a competitor $Y$ with all listed lengths smaller than $s$ gives $v=X-Y$ with $B_Wv\ge0$ and $2sA_ev=s^2-\|D_eY\|^2+\|D_ev\|^2>0$. A strict opener $v$ in turn gives a better competitor $X-\epsilon v$ for small $\epsilon>0$. This also shows why a blocked pattern fixes its threshold. The reversed wall constraints use the original facet offsets, so the minimax value depends on the pattern alone.

\subsection{Deleting contacts}
Call an induced subconfiguration on at least two labels a \emph{rigid core} if its own cone, with all its internal contacts and active walls, is zero. This is equivalent to isolation in its own $K_s$, by the segment test and normalized secants. It is checkable by full column rank and a strictly positive dependence on the induced rows. Indeed a zero cone says that the rows positively span the full dual. Express the negative of each row by a nonnegative combination and sum.

For $0<s\le T$ use the following parallel version of the release argument in \cite[proof of Theorem 9.1]{Co}. Set $K_T^+=\varnothing$. Start at $E_0=E,W_0=W$. At each step set
\begin{align}
 C_j&=C(E_j,W_j),\qquad H_j=\{e\in E_j:A_e|_{C_j}=0\},\notag\\
 E_{j+1}&=\{e\in E_j:D_e|_{C_j}=0\},\qquad
 W_{j+1}=\{w\in W_j:B_w|_{C_j}=0\}.\label{eq:delete}
\end{align}
Here restriction to zero means identically zero on the cone. In particular $E_{j+1}\subset H_j$. If $H_j=\varnothing$ (including $E_j=\varnothing$), stop with \emph{depth} $k=j$. If $H_j\ne\varnothing$ and $E_{j+1}=E_j$, stop with a rigid core. All tests are linear feasibility tests. One can test $D_e$ by its individual signed coordinates.

\begin{theorem}[Component structure]\label{t:component}
For $0<s\le T$, each connected component $U$ of $K_s$ has a largest rigid core $I$, allowing $I=\varnothing$. Precisely the labels in $I$ are fixed throughout $U$. In the affine space fixing those labels, $U$ is the closure of its interior and has local dimension $d(n-|I|)$ at every point. The iteration returns exactly $I$ as the endpoints of the terminal locked pairs, or the empty set at finite depth. Consequently
\[
 K_s^+=\bigcup_{\dim U=dn}U,\qquad
 K_s\setminus K_s^+=\bigcup_{\dim U<dn}U .
\]
Both sets are relatively open and closed in $K_s$.
\end{theorem}
\begin{proof}
The projection of a connected component to any rigid subconfiguration is a connected set containing an isolated point. Thus the subconfiguration is fixed. A union of rigid cores is rigid by restriction of velocities. Every core's internal rows survive the iteration inductively, since each cone still forces its velocities to zero.

At a locked step, each connected component of the remaining pair graph containing an edge moves by a common velocity $a$ on that cone. If $a\ne0$, pick a vertex with maximal projection onto $a$ and give just that vertex velocity $a$, all others zero. This respects the remaining walls and pair rows and gives a nonzero relative velocity on an incident edge. This contradiction proves rigidity of the terminal labels using the remaining rows alone. Any executed deletion that removes a pair increases the number of graph components, counting singletons. Endpoints of a removed pair cannot be joined by a path of retained pairs since their velocities would then coincide throughout $C_j$. The process terminates and any finite depth satisfies $k\le n-c$, where $c$ counts the initial components. More precisely $c+k\le n$. No terminal test is counted as a deletion. In particular a last deletion leading to an empty graph contributes one round.

For the converse geometric statement, at each moving step choose a relative interior vector $v_j\in C_j$ avoiding all proper subspaces $D_e v_j=0$ for removed pairs. There are finitely many excluded proper subspaces of $\operatorname{span} C_j$, so one vector suffices for all tests. A nonnegative linear form nonzero somewhere on $C_j$ is positive throughout its relative interior. Thus every removable wall and every pair outside $H_j$ has strictly positive derivative. At a finite final step with contacts, a relative interior vector makes every remaining pair derivative positive. If the graph is empty take the final vector to be zero. At a locked step omit the final motion. In all cases the vectors vanish on the core. Combine them as
\begin{equation}\label{eq:arc}
 z(r)=\sum_j a_j r^{2^j} v_j
\end{equation}
with positive constants chosen successively small. A removed wall opens at its first nonzero term. A removed pair opens linearly in that step's scale or, for a forced row, has first positive term $a_j^2 Q_e(v_j)r^{2^{j+1}}$. Choose $a_{j+1}$ small enough that the next linear term consumes less than half of each such gain. Earlier terms have zero relative displacement on that pair. All subsequent terms are higher order. Retained walls stay satisfied, as do inactive constraints for small $r$.

This makes every pair outside the core strict, holding the core fixed. Move the remaining points slightly toward an interior point to make their walls strict as well. For small $r$ the arc itself and the subsequent short segment stay in the component of $X$. There is now a relative open ball in the indicated affine space. This proves the dimension, density and fixed-label assertions, including when the entire tuple is locked. A core forces $\delta=s$ throughout its component. The remaining components admit dense strictly separated tuples. Compactness of the components and the fixed-label assertion give the two decompositions.
\end{proof}

\paragraph{An alternative proof of density.}
In any relatively open neighbourhood in a component, choose a tuple minimizing the total number of active pairs and walls. A sufficiently short ray in its cone stays in the neighbourhood. It cannot lose an active incidence since nearby points gain none. Hence every contact has zero relative velocity on the entire cone, by the exact quadratic identity, and each active wall has zero derivative. All contact endpoints therefore belong to the core. A label outside the core cannot touch a wall, since it could move toward an interior point. A small relative ball with the core held fixed now lies in the component by straight segments. This gives the full affine span in every neighbourhood, including at boundary tuples.

\begin{lemma}[Local paths]\label{l:paths}
For each $X\in K_s$, every sufficiently close $Y\in K_s$ can be joined to $X$ in $K_s$ by a path of length at most $3\|Y-X\|$ in the maximum site norm. The connected components of $K_s$ are path connected, relatively open and finite in number.
\end{lemma}
\begin{proof}
Use squared rows $L_e^Xv=2\langle D_eX,D_ev\rangle$ and put $r=\|Y-X\|>0$. For nearby $Y$, its active pattern $(S,W)$ is contained in that of $X$. With this pattern fixed, $X-Y$ satisfies the cone inequalities at $X$, since
\[
 L_e^X(X-Y)=\|D_e(X-Y)\|^2=-L_e^Y(X-Y),\qquad B_w(X-Y)=0 .
\]
Choose $u$ of norm at most one in the same cone with every pair row positive that can be positive. One may sum finitely many witnesses and rescale. If $L_e^Xu=0$ the identity implies $D_e(X-Y)=0$, hence $L_e^Yu=0$. On the other rows, continuity gives $L_e^Yu>8r$ for small $r$. There are finitely many patterns, so the neighbourhood is uniform in $Y$. As $\|D_e(X-Y)\|\le2r$, the vector
\[
                      v=2(X-Y)/r+u
\]
is in the cone at $Y$ and has norm at most three. Along the resulting feasible short segment, $\|Y+av-X\|\le r-a$ for sufficiently small $a\ge0$.

For completeness, arbitrarily short steps suffice. Set $R=\|Y-X\|$. Maximize $t\in[0,R]$ over $3$-Lipschitz maps $p:\R\to K_s$ with $p(0)=Y$ and $\|p(a)-X\|\le R-\min(a,t)$ for $a\ge0$. The constant map works at zero. These conditions are closed in the product topology, so compactness gives a maximizer. If $p(t)\ne X$ then $t<R$. Truncate at $t$, append a short segment as above and continue constantly. This increases $t$, a contradiction. The path components are therefore relatively open. Connectedness and compactness give the last assertions.
\end{proof}

\begin{corollary}[Which topological event matters]\label{c:h0}
For $0<s<T$ and all sufficiently small $h>0$, the cokernel of the inclusion
\[
 H_0(K_{s+h};\mathbb Q)\longrightarrow H_0(K_s;\mathbb Q)
\]
has a basis indexed by the lower-dimensional components of $K_s$. A jump occurs precisely if \emph{every} component meeting $M_s$ is among these missing components. Its size equals the difference between the best score on $K_s$ and the best score on its full-dimensional components.
\end{corollary}
\begin{proof}
By Lemma~\ref{l:paths}, singular zero-chains modulo endpoint boundaries have one generator per connected component. Each full-dimensional component contains a tuple with a positive spacing margin. Take the minimum of one such margin per component. Each such basis vector is hit for all smaller $h$, and none of the other basis vectors is hit. Apply \eqref{eq:jump}.
\end{proof}
Thus a jump forces a failure of surjectivity. A difference of Betti numbers alone does not record this map, since components can also split as the parameter increases. Also $M_s^+$ consists of local maxima on $K_s$, so Theorem~\ref{t:sharp} applies to the right trace even at a jump. In particular all jumps belong to the finite stress list of Lemma~\ref{l:stress}.

\begin{corollary}[A jump-free range in the cube]\label{c:bound}
In the unit $d$-cube a rigid core with a connected contact graph on $p$ labels has $(p-1)s\ge\sqrt d$, strictly if $p>2$. For $n\ge3$ there are no jumps for $0<s\le\sqrt d/(n-1)$ in the interior of the parameter domain.
\end{corollary}
\begin{proof}
Take any connected component of a rigid core. It must meet both walls of each axis or it could translate. On a spanning tree the sums of absolute coordinate increments are therefore at least one in every coordinate. The triangle inequality gives the bound. Equality forces each edge to have equal absolute increments in every coordinate. In each coordinate the path between the extreme values already uses the entire variation, so the tree is a path monotone in all coordinates. Its points lie on a body diagonal. An intermediate point could move transversely, contradicting rigidity. A two-label core at equality requires $s=\sqrt d$.
\end{proof}

\subsection{Two failures of converse in the square}
At $s=1$, $(0,1/2),(1,1/2)$ support a stress, yet one vertical motion increases the spacing quadratically. The midpoint fibres over fixed difference vectors are convex rectangles containing the square centre. Contracting them to that centre leaves $[-1,1]^2$ minus the open disk of radius $s$. At $s=1$ this retracts to a circle. Just above one it has four components, one per quadrant, each contractible by expansion toward its corner. The map on $H_0$ is surjective with a nonzero kernel, and $F_2=\sqrt2$ throughout.

For a missing component with continuous optimum set $s=4-2\sqrt3$, $b=s/2$, $a=1-s=\sqrt3 b$, $r=1-b$ and take
\[
 Z=(1,1),\quad W=(1,a),\quad V=(r,0),\quad
 P'=(a,1),\quad U=(0,r),\quad Q=(a,a).
\]
The pairs $ZW,WV,VQ,WQ$ and their diagonal reflections are contacts. Write velocities at $Z,W,V,Q$ as $(-p,-q),(-w,\xi),(\eta,l),(x,y)$ with $p,q,w,l\ge0$. The inequalities are
\[
 q+\xi\le0,\quad w+\eta\le\sqrt3(\xi-l),\quad
 x-\eta\le\sqrt3(y-l),\quad w+x\le0 .
\]
Hence $x-\sqrt3y\le-w-\sqrt3 q-2\sqrt3 l$, and likewise on interchanging axes. Adding gives $x+y\ge0$ while each is nonpositive. Equality forces all velocities to vanish. This six-site component therefore disappears. Theorem V3 of the companion manuscript \href{https://github.com/RunxuanMa/dyadic-separation/blob/c832b5d85923d4fb1f81e7f35125186ffb9b3976/papers/square/UnitSquareDistances.pdf}{\emph{Maximum Sum of Pairwise Euclidean Distances in the Unit Square Under a Minimum Separation Constraint}} gives an analytic optimum on the interval $1/2<t<(\sqrt7-1)/3$ containing this spacing. The example of a spine with a seventh free disk is classical \cite[Fig.~2]{Spine}. A seventh point can be placed anywhere sufficiently close to the origin in the square since $r>s$ and $\sqrt2 a>s$. This gives a continuum of local maxima of $\delta$ with a free point. Finiteness of critical values and finiteness of score maximizers are separate statements.

\section{Exact one-sided powers and coefficients}\label{sec:powers}
\subsection{How fast can the separation increase?}
Use the iteration \eqref{eq:delete}. Its distinction between $A_e$ and the full vector $D_e$ is essential. A pair forced to have zero length derivative can have a transverse motion, which frees it at the next scale.

\begin{theorem}[Local opening rate]\label{t:opening}
Suppose $\delta(X)=s>0$. Define
\[
 \omega_X(r)=\max_{Y\in P^n,\ \|Y-X\|\le r}\big(\delta(Y)-s\big).
\]
If the algorithm locks, $\omega_X$ is zero for all small $r$. Otherwise its depth $k$ gives
\[
 \omega_X(r)=\Theta\big(r^{2^k}\big).
\]
Thus a finite sequence of linear feasibility tests determines the exact local power.
\end{theorem}
\begin{proof}
The locked case follows from Theorem~\ref{t:component}. At finite depth the arc \eqref{eq:arc} gives $\|z\|=O(r)$ and opens every pair by at least a constant times $r^{2^k}$, since any remaining final pairs open linearly at the last scale. If $E_k=\varnothing$, the forced contacts removed in round $k-1$ already have quadratic gains of order $r^{2^k}$. All constants here and below are uniform over the finite row sets for this fixed $X$. Rescale $r$ by a constant if necessary.

Conversely take $X+z\in K_s$ with $\|z\|\le r$. Inductively
\begin{equation}\label{eq:scale}
 \|D_ez\|=O(r^{2^j})\quad(e\in E_j),\qquad
 \dist(z,C_j)=O(r^{2^{j+1}}).
\end{equation}
The first estimate holds for $j=0$. Given it, the violations of the pair rows are bounded by $Q_e(z)=O(r^{2^{j+1}})$ and the wall rows hold exactly. Hoffman's error bound for the fixed linear system \cite{Ho} gives the second estimate. The next retained differences vanish on $C_j$, proving the induction. If $k>0$, choose $e\in H_{k-1}$. This row vanishes on $C_{k-1}$. Even when $E_k$ is empty we therefore have $A_ez=O(r^{2^k})$ as well as $Q_e(z)=O(r^{2^k})$, which bounds the spacing gain by \eqref{eq:quad}. All these estimates hold for arbitrary feasible displacements, including those with oscillating directions. At depth zero use Lipschitz continuity of $\delta$.
\end{proof}

\paragraph{Comparison with equality measurements.}
At any positive-spacing local score maximum, freeze \emph{all} active rows as equalities and form the residual vector
\[
 {\cal R}_X(z)=\big((A_ez+Q_e(z))_{e\in E},(B_wz)_{w\in W}\big).
\]
Its derivative is injective by Theorem~\ref{t:sharp}. A positive lower bound on the unit sphere for the norm of this derivative, together with the quadratic remainder, gives $\|{\cal R}_X(z)\|^2=\Theta(\|z\|^2)$. The corresponding half-order in the convention of \cite{GHT} is always one. With the original inequalities the same tuple can have opening order $2^k$ for arbitrarily large $k$ (Theorem~\ref{t:family}).

The order of the slowest opening contact makes the difference explicit. At any $X$ with $\delta(X)=s>0$ and finite depth $k$, let $\gamma$ range over analytic arcs from $X$ in $P^n$ with $\delta(\gamma(t))>s$ for small $t>0$. Write $q$ for the least vanishing order of the coordinates of $\gamma-X$ and $b_e$ for the order of $\|\gamma_i-\gamma_j\|^2-s^2$ for $e=ij\in E$. Then
\[
 2^k=\min_\gamma\,\frac{\max_{e\in E} b_e}{q}.
\]
Indeed, the minimum of the positive gains has order $\max_e b_e$, since inactive pairs have slack and $s>0$. The upper bound in Theorem~\ref{t:opening} gives $\max_e b_e\ge 2^k q$. The polynomial arc~\eqref{eq:arc} has $q=1$ and attains equality.

\subsection{The right trace and its coefficient}
\begin{theorem}[Right-hand classification]\label{t:right}
Let $0<s<T$. If some $X\in M_s^+$ has $\delta(X)>s$, then $F(s+h)=F(s+)$ for all sufficiently small $h>0$. Otherwise take
\[
 k_*=\min_{X\in M_s^+} k(X).
\]
For a finite positive constant $a$ one has
\begin{equation}\label{eq:right}
 F(s)-F(s+h)=\underbrace{F(s)-F(s+)}_{\text{jump}}+
               a h^{\,2^{-k_*}}+o(h^{\,2^{-k_*}}),\qquad h\downarrow0 .
\end{equation}
Every cluster point of right-hand optimizers has depth $k_*$. The displacement from that limit along the converging sequence is $\Theta(h^{2^{-k_*}})$. For $n>v(P)$ the constant-trace alternative is impossible. In the nonconstant case a square root occurs precisely if all trace maximizers have a stress and at least one has no residual stress after the first deletion.
\end{theorem}
\begin{proof}
The slack alternative follows by inclusion. Otherwise every trace maximizer is a sharp local maximum on $K_s$. In a sufficiently small closed ball around each such $X$ take the maximum over $K_{s+h}$. Theorem~\ref{t:opening} and Lipschitz continuity of $S$ give loss at most $O(h^{2^{-k(X)}})$. Sharpness and the opposite opening bound give loss at least a positive multiple of the same power. The local optimal configurations have that displacement scale. Bounded semialgebraic germs with these orders have positive leading coefficients. All global optimizers lie in these finitely many disjoint balls for sufficiently small $h$, since every cluster point belongs to $M_s^+$. The smallest loss comes from the smallest depth, then the smallest coefficient. The stress test follows from Lemma~\ref{l:stress}, which also applies to residual rows.
\end{proof}

\paragraph{A stress test for every depth.}
For a trace maximizer $X$ let $\mathcal S_j(X)$ mean that a nonzero nonnegative dependence is supported on the rows left after $j$ deletions. For any $k\ge0$ in the nonconstant case,
\[
 k_*=k \quad\Longleftrightarrow\quad
 \begin{cases}
  \mathcal S_j(X) \text{ for every } X\in M_s^+ \text{ and every } j<k,\\
  \neg\mathcal S_k(X) \text{ for some } X\in M_s^+ .
 \end{cases}
\]
Indeed the same strict interior point excludes a dependence on the residual walls alone. Before the first open step a forced pair yields a dependence by the finite alternative. At the first open step a simultaneous strict velocity on the remaining pairs excludes one. A right-trace winner never locks. Taking the minimum over the winners proves the claim, including the case of an empty final pair set.

A local coefficient can be computed without a Puiseux expansion of the coordinates. Fix $X\in M_s^+$ at contact, put $k=k(X)$ and $b_j=\mathbf1_{\{j=k\}}$. Define $\mathcal V_X$ by the following inequalities on $v_0,\ldots,v_k\in\R^{dn}$.
\begin{align}
 B_{W_j}v_j&\ge0,\qquad A_{E_j}v_j\ge b_j\mathbf1
                 &&(0\le j\le k),\notag\\
 A_e v_j+Q_e(v_{j-1})&\ge b_j
                 &&(1\le j\le k,\ e\in H_{j-1}\setminus E_j).\label{eq:jets}
\end{align}
When $E_k$ is empty, the last first-line pair constraint is vacuous and the final transition constraints still have right side one. The second line passes the gain from transverse motion to the next scale. The conditions make no assumption that an optimal curve has only these powers.

\begin{theorem}[Finite coefficient formula]\label{t:jets}
The local leading coefficient at $X$ is the attained minimum
\[
 a_X=\min_{\mathcal V_X}(-g\cdot v_0),\qquad
 a=\min_{\substack{X\in M_s^+\\ k(X)=k_*}}a_X
\]
in the nonconstant case of Theorem~\ref{t:right}. At depth zero this is a linear program.
\end{theorem}
\begin{proof}
The following argument also proves existence of the leading limit directly. Write $L(h)$ for the loss of the best point in a fixed small closed ball around $X$, measured from $S(X)$. Put $h=r^{2^k}$, choose a sequence realizing $\liminf_{h\downarrow0}L(h)/r$ and take maximizing displacements $z=O(r)$ there. Along a subsequence let $v_0=\lim z/r$. For $1\le j\le k$, use the Euclidean product inner product to project $z/r^{2^j}$ orthogonally off the common kernel of the linear map
\[
 L_j=(B_{W_j}, A_{H_{j-1}}, D_{E_j}).
\]
All these rows vanish on $C_{j-1}$. Hence \eqref{eq:scale} bounds $L_j z/r^{2^j}$, and injectivity on the orthogonal complement bounds the projections. Equivalence of norms in finite dimension lets us use the same order estimates for the maximum of the site norms. Pass to simultaneous limits $v_j$. The projections preserve exactly the displayed rows. For $e\in E_j$ the quadratic term at scale $r^{2^j}$ vanishes after division. For $e\in H_{j-1}\setminus E_j$ it tends to $Q_e(v_{j-1})$ because the preceding projection preserves $D_e$. Dividing \eqref{eq:quad} at these scales gives \eqref{eq:jets}. Taylor expansion gives $-g\cdot v_0=\liminf L(h)/r$. Thus a feasible tuple attains this lower limit.

For the reverse comparison, start with any feasible tuple and multiply all vectors by a common factor $c>1$. In the second line of \eqref{eq:jets} this creates slack at least
\[
 (c-1)b_j+c(c-1)Q_e(v_{j-1}).
\]
The final positive right sides in the first line are strict as well. Perturb the scaled vectors successively from $j=0$ upward, adding arbitrarily small positive multiples of the generic vectors used in \eqref{eq:arc}. This opens every removable wall and each unforced row of $E_j$. It makes $D_e v_j\ne0$ for each removed forced pair, avoiding finitely many exceptional scalar choices. At a transition initially tight with $b_{j+1}=Q_e(v_j)=0$, this change makes its quadratic term positive while its next linear term is still zero. Maintain all earlier strict inequalities by choosing the next perturbation small enough. In particular, do not perturb $v_{j+1}$ before repairing the transition out of $v_j$. Nonnegative constraints on $C_j$ are preserved by addition within the cone. Rows in $H_j$ and differences on $E_{j+1}$ are identically zero on $C_j$.

Use the resulting vectors in $z(r)=\sum_j r^{2^j}v_j$. On each pair the first relevant coefficient is now strictly positive at an earlier scale or strictly larger than one at the last scale. The transition row accounts for the sum of the two terms of the same order. This absorbs the $h^2/(2s)$ term. The wall inequalities hold by the first nonzero coefficient, or identically. These arcs are feasible at $s+h$ and their leading loss is $-g\cdot v_0$ for the perturbed vector. Let the perturbations tend to zero and $c\downarrow1$. The upper limit of $L(h)/r$ is therefore at most the objective of every feasible tuple. Together with the lower-limit tuple this proves existence, comparison and attainment. No expansion of an optimizing arc was needed.
\end{proof}

\subsection{The left derivative and the order of a flat contact}
\begin{theorem}[Left-hand classification]\label{t:left}
For $0<s\le T$ put
\[
 L_X=\{w:B_Ww\ge0,\ A_Ew\ge-\mathbf1\},\qquad
 \ell_X=\max_{L_X}g\cdot w,\qquad
 \ell=\max_{X\in M_s}\ell_X .
\]
Then $F(s-h)-F(s)=\ell h+O(h^2)$, with $0\le\ell<\infty$. If $\ell=0$, put
\[
 b=\max_{X\in M_s}\ \max_{\substack{w\in L_X\\ g\cdot w=0}}
                  \tfrac12\,w^{\mathsf T}\nabla^2S(X)w .
\]
The difference is then $b h^2+o(h^2)$. If $b=0$ it vanishes identically near $s$ on the left. For $n>v(P)$ this last alternative is excluded.
\end{theorem}
\begin{proof}
The recession cone of $L_X$ is $C(E,W)$, on which the score derivative is strictly negative off zero. Thus the maximizing face is nonempty and compact. Every fixed $w\in L_X$ gives a feasible straight motion $X+hw$ at $s-h$ for small $h$, by the supporting plane inequality for the norm.

By left continuity, optimizers at $s-h$ approach $M_s$. In a neighbourhood of $X\in M_s$ write them as $X+z$. If $\|z\|/h$ were unbounded, passage to unit directions in \eqref{eq:quad}, with $h$ replaced by $-h$, would give a nonzero cone vector with $g\cdot v\ge0$. Thus $z=O(h)$ uniformly over the finite set. Now $z/h$ violates $L_X$ by $O(h)$, so Hoffman's bound and Taylor expansion give the upper estimate. The straight motions give the reverse estimate.

If $\ell=0$, scaling shows $g\cdot w\le0$ on the entire wall cone. Any subsequential limit of optimizing $z/h$ lies on the zero face. Dropping the nonpositive linear term gives the upper second-order bound, and straight motions on the face attain the lower bound. If $b=0$, every such face consists of zero alone. Indeed a nonzero zero-curvature vector in the face would be an infinitesimal homothety by the argument of Theorem~\ref{t:sharp}, hence a forbidden translation since $g\cdot w=0$. A nonzero wall direction of zero derivative scales into that face. Strict negativity on the wall cone off zero therefore makes $X$ locally optimal even without separations. Compactness gives a left plateau.
\end{proof}

\subsection{Coexistence, slope changes and analytic continuation}
Define the multiplier polyhedron at a local maximum by
\[
 \Lambda_X=\{(\lambda,\mu)\ge0:-g=A_E^{\mathsf T}\lambda+B_W^{\mathsf T}\mu\}.
\]
It is nonempty by separation. Linear programming duality gives
\[
 \ell_X=\min_{\Lambda_X}\sum_e\lambda_e,\qquad
 a_X=\max_{\Lambda_X}\sum_e\lambda_e\quad(k=0).
\]
At positive depth a stress makes the second supremum infinite. For a regular right branch the linear approximation has $O(h^2)$ remainder as shown below. This is a direct sensitivity calculation in the spirit of \cite{BS}, valid even when the active rows are dependent.

\paragraph{A forward motion suffices for a quadratic error bound.}
Suppose one $X\in M_s$ admits $v$ with $Bv\ge0$ and $A_ev\ge1$ on all its active rows. Then
\[
 r=\max_{X\in M_s,\ v\ {\rm as\ above}}g_X\cdot v,\qquad
             0\le F(s+h)-F(s)-hr\le Ch^2
\]
for sufficiently small $h>0$. In fact the tangent ray for each such pair is feasible and convexity gives its linear lower bound. One witness thus gives $O(h)$ loss. Given any sequence of optimizers as $h\downarrow0$, compactness and sharpness give, on a subsequence, $X_h=X+h v_h$ with $X\in M_s$ and $v_h\to v$. Passing to the limit in the active rows gives the forward inequalities. The resulting score derivative dominates every linear lower bound, so the maximum is attained. Moreover the squared constraints give $A_e v_h\ge1-C_0h$ for a fixed $C_0$ along this subsequence. Thus $v_h+C_0hv$ is an admissible forward velocity at $X$. Apply the maximum formula and Taylor expansion to obtain the upper bound on the subsequence. If no uniform constant existed, a sequence with the error divided by $h^2$ tending to infinity would contradict this argument.

\begin{corollary}[A test for inequivalent optimizers]\label{c:tied}
At an interior point of continuity, a strict upward change $F'_-(s)<F'_+(s)$ implies at least two inequivalent maximizing tuples. For a single orbit with finite slopes, their downward difference $F'_-(s)-F'_+(s)$ is the range of the total pair multiplier on $\Lambda_X$.
\end{corollary}
\begin{proof}
For a single orbit continuity makes every maximizer accessible by symmetry. If the slope is finite on the right the trace has slack or depth zero. The slack case has both slopes zero. Otherwise use the two dual formulae and $F'_-(s)=-\ell_X$, $F'_+(s)=-a_X$. A negative infinite right derivative cannot give the stated upward change.
\end{proof}

The finite orbit count and semialgebraicity imply that the coexistence set is a finite union of intervals and points. In the interiors of common refined intervals of persistent coexistence the corresponding score germs agree identically. Two distinct analytic score germs feasible on both sides exchange their order exactly at odd order of vanishing of their difference. Even order gives tangency without an order exchange. This parity rule requires both domains. A merging of two coordinate branches at the same orbit can have different one-sided derivatives without coexistence. At a jump the right trace is disjoint from the maximizing fibre. These tests separate change of domain, change of orbit and loss of differentiability.

Consider a punctured branch of \emph{global} maximizers approaching $s>0$. Its limit lies in $M_s$ from the left and in $M_s^+$ from the right. Both sets consist of local maxima on $K_s$. Choose a fixed independent active subsystem on the punctured branch after finite refinement. If it remains nonsingular at its limit, the implicit function theorem extends the coordinates analytically there. A fractional leading power requires rank loss in every continuing basis, even though a different basis of the limiting configuration is nonsingular by Theorem~\ref{t:sharp}. Formula \eqref{eq:right} classifies the first nonconstant term. It imposes no such restriction on all later Puiseux terms.

\paragraph{Why global optimality is needed at the limit.}
Let $P$ be the convex hull of $A=(-1,0)$, $B=(1,0)$, $C=(0,2)$ and $H=(0,-1/10)$. The four points $A,B,C,R=(0,r)$, with $0<r<2/5$ and $t=\sqrt{1+r^2}$, have just the contacts $AR,BR$. Adding the contact inequalities gives
\[
 2r v_{R,y}\ge v_{A,x}-v_{B,x}+r(v_{A,y}+v_{B,y})
 \ge(1-r/10)(v_{A,x}-v_{B,x})\ge0 .
\]
The score gradient at $R$ is $(0,2r/t-1)$, and the gradient at $C$ points strictly up. At $A$ it is $(-1-1/\sqrt5-1/t,-2/\sqrt5-r/t)$ and has strictly negative product with both wall-cone generators $(1,-1/10)$ and $(1,2)$. Reflection deals with $B$. Equality of the total derivative to zero forces $A,B,C$ stationary and $v_{R,y}=0$, then the two contacts force $v_{R,x}=0$. These are sharp local maxima. At $r=0$ the vertical velocity of $R$ annihilates every active row and moving $R$ downward strictly increases the score. A limit of local maxima need not have a nonsingular active basis.

\subsection{The collision endpoint and a square growth law}
At $t=0$ an optimizer is a vertex multiset. Indeed if one site were a nonvertex, moving it in both directions on its face and using convexity would force its distance to every other site to be affine on that segment. A second site at the moving point would contribute an absolute value with a kink. Every other site must therefore be distinct from it and on the line of motion. Constancy forces equal numbers on the two sides. The moving site lies between the extremes, so the transverse displacement of Theorem~\ref{t:sharp} strictly improves the score. Thus $M_0$ is finite.

For $X\in M_0$ write $I_p$ for the labels at an occupied vertex $p$, $m_p=|I_p|$, and $T_pP$ for the inward tangent cone. Define
\[
 c_p=\sum_{q\ne p}m_q\,\frac{q-p}{\|q-p\|},\qquad
 C_p=\min_{\substack{v_i\in T_pP,\ i\in I_p\\
                     \|v_i-v_j\|\ge1\ (i\ne j\text{ in }I_p)}}
 \left(\sum_{i\in I_p}c_p\cdot v_i-
       \sum_{\substack{i<j\\i,j\in I_p}}\|v_i-v_j\|\right).
\]
\begin{theorem}[Decoupling at zero]\label{t:zero}
As $t\downarrow0$,
\[
 F(0)-F(t)=a_n(P)t+O(t^2),\qquad a_n(P)=\min_{X\in M_0}\sum_p C_p.
\]
The coefficient is zero exactly when some optimizer has no repetition, in which case the value has a plateau. For the unit square, $a_n([0,1]^2)=\Theta(n^{5/2})$ as $n\to\infty$.
\end{theorem}
\begin{proof}
The right directional derivative of the score in a wall direction is the negative of the sum of the displayed objectives before minimization. A nonzero direction of derivative zero would, by convexity and maximality, give a whole segment of maximizers. Thus this sum dominates a positive constant times the displacement norm by compactness on the unit wall cone. It is continuous and positively homogeneous. The expansion has uniform quadratic error near $X$ since coincident pairs contribute their exact linear-in-scale norms. This gives sharpness at zero and coercivity of each cluster objective. Its feasible set is closed and nonempty, and a repeated cluster has strictly positive cost.

Moving the clusters by $t$ times any fixed minimizing velocities is feasible for all sufficiently small $t$. This gives an $O(t)$ upper bound on the loss. Conversely every optimizer is then $O(t)$ from $M_0$ by compactness and sharpness. Dividing the displacements by $t$ yields feasible cluster velocities, bounded uniformly for fixed $n$. The expansion proves the claimed remainder and coefficient.

In the square write $n=4q+r$, $0\le r<4$. The optimal corner multiplicities are $q$ or $q+1$, with the two excess units opposite if $r=2$. To check this directly, cyclically order the four counts $m_i$ and write $A=m_1+m_3$, $B=m_2+m_4$. The score is
\[
 AB+\sqrt2(m_1m_3+m_2m_4).
\]
At fixed $A,B$ balance each opposite pair. The resulting expression is
\[
 \frac{\sqrt2}{4}n^2+
 (1-\sqrt2/2)AB-\frac{\sqrt2}{4}
                 \big(\mathbf1_{A\ {\rm odd}}+\mathbf1_{B\ {\rm odd}}\big).
\]
For odd $n$ the parity penalty is fixed. For even $n$ compare the best even and odd choices of $A$, which gives the stated pattern.

In inward coordinates each component of $c_p$ is at least $q+q/\sqrt2$ and at most $(q+1)(1+1/\sqrt2)$. The within-cluster distance sum is at most $(m_p-1)\sum_{i\in I_p}\|v_i\|_1$ by the triangle inequality. Hence the cost is bounded above and below by positive constant multiples of $q\sum_i\|v_i\|_1$ for $q\ge1$. For $m$ unit-separated points in a quadrant the minimum sum of their $\ell^1$ norms has order $m^{3/2}$ as $m$ grows. A square lattice gives the upper bound. Disjoint disks of radius $1/2$ show that at most $4(R+1/2)^2$ points can have norm at most $R$, giving the lower bound with $R=\sqrt m/5$ for large $m$. Sum over the four corners.
\end{proof}
The remainder here is for fixed $n$. The growth law concerns the sequence of one-sided derivatives and does not interchange a limit in $n$ with a limit in $t$.

\paragraph{Explicit bounds for the square.}
We record the constants obtained by an independent comparison in Lean. With each unordered pair counted once,
\[
 \frac{n^2\sqrt n}{4800}\le a_n([0,1]^2)\le 2n^2\sqrt n
 \qquad(n\ge200).
\]
Write $m(v)=|v_1|+|v_2|$. For a corner $P$ and an inward velocity $v$ put $L(P,Q;v)=\langle Q-P,v\rangle/\|Q-P\|$ if $Q\ne P$ and $L(P,P;v)=-m(v)$. For $P_1,P_2,P_{12}$ obtained by flipping the respective coordinates, put $\Delta_R=\|P-Q\|-\|R-Q\|$. The four possibilities for $Q$ give
\[
 L(P,Q;v)\ge \frac{m(v)}{50}
 +\frac34\bigl(|v_1|\Delta_{P_1}+|v_2|\Delta_{P_2}\bigr)
 +\frac{m(v)}5\Delta_{P_{12}} .
\]
Moving one label from $P$ to $R$ cannot improve an optimal corner tuple. Summing over all labels $Q$, including the moved label, gives $\sum_Q\Delta_R\ge-\|P-R\|\ge-2$. For tied labels use $-\|v_i-v_j\|\ge-m(v_i)-m(v_j)$. Summing $L$ also includes negative self terms, so the total loss coefficient is at least $(n/50-2)\sum_i m(v_i)\ge(n/100)\sum_i m(v_i)$.

Let $k=\lfloor\sqrt n/3\rfloor$. At each corner the velocities with $m(v)<k/4$ lie in $[-k/4,k/4)^2$, partitioned into $k^2$ half-open squares of side $1/2$. Unit separation permits at most one per cell. Since $4k^2\le n/2$ and $k\ge\sqrt n/6$, the sum of the masses is at least $n\sqrt n/48$. For the upper bound assign distinct lattice points in $\{0,\ldots,\lfloor\sqrt n\rfloor\}^2$ to the labels, reflecting each into its inward quadrant. The cost is at most $n\sum_i m(v_i)\le2n^2\sqrt n$.

\section{Attaining the smallest possible exponent}\label{sec:examples}
The upper bound $k\le n-1$ is attained by global optimizers, even with a unique maximizing orbit. Dimension is allowed to vary in this statement. We give the planar example first.

\subsection{Three points in a rational trapezoid}
\begin{proposition}\label{p:trap}
In $P=\{(x,y):x\ge0,\ 0\le y\le1,\ x+y/2\le1\}$, $F(t)=2+\sqrt2$ for three points up to $t=1$. For all sufficiently small $h=t-1>0$ put $a=\sqrt{t^2-1}$ and $c=\sqrt{2a}$. The unique maximizing set, its score and its leading loss are
\begin{align*}
 &\{(0,a),(1,0),(c,1)\},\qquad F(t)=2t+\sqrt{1+(1-c)^2},\\
 &F(1)-F(1+h)=2^{1/4}h^{1/4}+O(h^{1/2}).
\end{align*}
\end{proposition}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=3.35,font=\small,>=stealth]
\foreach \p in {0,1.85}{
 \begin{scope}[shift={(\p,0)}]
 \draw[fill=ink!4,draw=ink,thick] (0,0)--(1,0)--(.5,1)--(0,1)--cycle;
 \end{scope}}
\draw[accent,line width=1.3pt] (1,0)--(0,0)--(0,1);
\draw[ink,dashed](0,1)--(1,0);
\foreach \x/\y/\lab/\side in {0/0/A/left,0/1/C/left,1/0/B/right,.5/1/D/right}{
 \fill[ink](\x,\y)circle(.017) node[\side]{$\lab$};}
\begin{scope}[shift={(1.85,0)}]
 \draw[accent,line width=1.3pt] (1,0)--(0,.0882)--(.42,1);
 \draw[ink,dashed](.42,1)--(1,0);
 \draw[->,rust,thick](0,1.065)--(.42,1.065) node[midway,above]{$c$};
 \draw[->,rust,thick](-.06,0)--(-.06,.0882) node[midway,left]{$a$};
 \foreach \x/\y in {1/0,0/.0882,.42/1}{\fill[accent](\x,\y)circle(.017);}
\end{scope}
\node[ink] at (.5,-.2){$t=1$};
\node[ink] at (2.35,-.2){$t>1$};
\end{tikzpicture}\par
\caption{The two unit contacts in the trapezoid open in succession. The vertical displacement $a$ forces a horizontal displacement $c$ with $c^2=2a$. The dashed side accounts for the leading loss}\label{fig:trap}
\end{figure}
\begin{proof}
Use $A=(0,0)$, $B=(1,0)$, $C=(0,1)$, $D=(1/2,1)$. Convexity reduces the unrestricted problem to vertex triples. Repetition gives at most $2\sqrt2$. The four perimeters for $ABC,ABD,ACD,BCD$ are $2+\sqrt2,1+\sqrt5,(3+\sqrt5)/2,\sqrt2+(1+\sqrt5)/2$. Thus only $ABC$ maximizes. In a product decomposition of any maximizing tuple into vertex triples every output must be a permutation of $ABC$. Independence forces all three supports to be singletons.

The right-hand tuple in Fig.~\ref{fig:trap} is feasible near one and tends to $ABC$. Compactness places every maximizer in a small convex neighbourhood after relabelling. Write its coordinates as $A_x,A_y,\ldots$. In that neighbourhood the partial derivatives in $A_x,A_y,B_y,C_x$ are negative, those in $B_x,C_y$ positive, by evaluation at $ABC$. The sloping wall gives
\[
 (A_y-B_y)^2\ge t^2-(1-B_y/2)^2=a^2+B_y-B_y^2/4>B_y^2.
\]
Thus $A_y>B_y$, $A_y\ge a$ and $t^2\le(1-A_x)^2+A_y^2$ gives $A_x\le A_y^2$. Moreover
\[
 (C_x-A_x)^2\ge a^2+2A_y-A_y^2\ge2a.
\]
The middle expression exceeds $A_y^4\ge A_x^2$, so $C_x>A_x$ and $C_x\ge c$. The proposed tuple dominates in all signed coordinates. Integrate the derivative signs on the joining segment. Finally $c=2^{3/4}h^{1/4}(1+O(h))$ gives the expansion.
\end{proof}

\paragraph{An explicit remainder.}
The formal comparison uses squared lengths in a coordinate neighbourhood of radius $1/10$ about the three vertices. It gives the same orbit and, for all sufficiently small $h>0$,
\[
 \left|F(1)-F(1+h)-2^{1/4}h^{1/4}\right|\le4\sqrt h .
\]
Indeed $\sqrt{2h}\le a\le\sqrt{2h}+h$ and $a\le2\sqrt h$. Thus $0\le\sqrt a-(2h)^{1/4}\le\sqrt h$. Write $d=\sqrt{1+(1-c)^2}$ and $m=\sqrt2-\sqrt a$. Then $d^2-m^2=a$ and $d+m\ge1$, so $0\le d-m\le a$. Substitution gives the bound.

\subsection{Solving three coefficient problems}\label{sec:workedjets}
We solve \eqref{eq:jets} in ordinary spacing units. The two square examples use the optimal orbits from the companion classification (five sites, row II, and six sites, row VI). In each case the orbit is the limit of global right-hand optimizers, so its local coefficient equals the global one by Theorems~\ref{t:right} and~\ref{t:jets}. We write $v_j(P)$ for the velocity of the site $P$ at level $j$.

\paragraph{Five sites in the square.}
At $s=1/2$ the four corners and $M=(1/2,0)$ have two contacts, both along the bottom edge. Their linear rows and the side walls force all three horizontal speeds there to vanish. Both contacts admit relative vertical motion, so $k=1$. Let $u,m,w\ge0$ be the three upward speeds from left to right. The top corners may be held fixed, since moving them costs a nonnegative amount by Theorem~\ref{t:sharp} and does not affect any pair constraint. The two level-one rows reduce to
\[
 a+(m-u)^2\ge1,\qquad -a+(m-w)^2\ge1,
\]
where $a$ is the horizontal speed of $M$ at level one. Indeed the bottom corners' level-one horizontal speeds can only tighten these rows, so we set both to zero. The objective is
\[
 \frac4{\sqrt5}m+\left(1+\frac1{\sqrt2}\right)(u+w).
\]
Adding the rows gives $1\le m^2+(u^2+w^2)/2\le(m+3(u+w)/4)^2$. Since $1+1/\sqrt2>3/\sqrt5$, the minimum is $4/\sqrt5$, attained at $m=1$ with $u=w=a=0$.

\paragraph{Six sites after a jump.}
At $s=2-\sqrt2$ take the right limit
\[
 O=(0,0),\quad Y=(0,1),\quad T=(s,1),\quad R=(1,s),\quad K=(1,0),\quad Q=(q,r),
\]
where $z=\sqrt{s^2/(1+s^2)-1/4}$ and $(q,r)=(s/2+z,1/2-sz)$. Direct substitution gives the contacts $YT,TR,RK,OQ,TQ$ and $0.36<q<0.37$, $0.45<r<0.46$. The first three rows and the walls force $v_0(T)=v_0(R)=0$, $v_0(Y)=(0,-y)$ and $v_0(K)=(-p,0)$ with $y,p\ge0$. Indeed $T$ can move only right and down, $R$ only left and up, and $TR$ forbids all four motions. Moving $Q$ by $(1,-3/5)$ makes both remaining rows strict. The only retained contact is $TR$, which opens linearly at the next level. Thus $k=1$.

Setting the velocities at $O,Q$ to zero minimizes their independent contribution by Theorem~\ref{t:sharp}. Write $a=v_1(T)_x$, $b=v_1(R)_y$. Setting $v_1(Y)_x,v_1(T)_y,v_1(R)_x,v_1(K)_y$ to zero relaxes the three rows as much as their walls permit. The resulting constraints are
\[
 a+\frac{y^2}{2s}\ge1,\qquad b+\frac{p^2}{2s}\ge1,\qquad -a-b\ge\sqrt2 .
\]
Taking $a=1-y^2/(2s)$ and $b=1-p^2/(2s)$ maximizes $-a-b$. Thus the three inequalities are feasible exactly when $y^2+p^2\ge 2s(2+\sqrt2)=4$. The cost is $w_Y y+w_K p$ with
\[
 w_Y=C+\frac{1-r}{\|Y-Q\|},\qquad
 w_K=C+\frac{1-q}{\|K-Q\|},\qquad
 C=1+\frac1{\sqrt2}+\frac{1-s}{\sqrt{1+(1-s)^2}} .
\]
Here $w_Y>w_K>0$ since $r(1-r)>q(1-q)$. The minimum $2w_K$ is attained at $(y,p,a,b)=(0,2,1,-1-\sqrt2)$. This coefficient describes the square-root loss after subtracting the jump.

The two square coefficients can be checked directly against the coordinates. The five-site midpoint rises by $\sqrt{h+h^2}$. In row VI, $(1-c_6)^2=t^2-(1-\sqrt{2t-1})^2$ has derivative $2s(1+1/(1-s))=4$ at $t=s$. Thus $K$ moves left by $2\sqrt h+O(h^{3/2})$, while all other sites change by $O(h)$. Numerically $2w_K\approx5.801655$.

\paragraph{The trapezoid.}
At $ABC$ of Proposition~\ref{p:trap}, the walls and $AB,AC$ force $v_0(A)=v_0(B)=0$ and $v_0(C)=(x,0)$ with $x\ge0$. Only $AB$ survives. Its linear row and the remaining walls force $v_1(A)=(0,y)$ with $y\ge0$ and $v_1(B)=0$, so $AB$ is released transversely and $k=2$. The $AC$ transition at level one and the $AB$ transition at level two require
\[
 x^2/2\ge y,\qquad y^2/2\ge1 .
\]
Indeed $v_1(C)_y\le0$ and $v_2(B)_x-v_2(A)_x\le0$. Setting all unspecified coordinates to zero realizes these reduced constraints. Taking $y=\sqrt2$ and $x=\sqrt{2\sqrt2}$ minimizes $x/\sqrt2$, giving $2^{1/4}$ as in Proposition~\ref{p:trap}.

\subsection{A sharp family for all depths}
\begin{theorem}[Global attainment in dimension $n-1$]\label{t:family}
For every $d\ge2$ there is a $d$-polytope with $d+2$ vertices for which the $n=d+1$ site problem has a unique maximizing orbit on $[0,1+\eta]$ for some $\eta>0$. The value is constant on $[0,1]$. At spacing one the maximizing tuple has deletion depth $d$. The branch to the right is given by $d$ successive square roots, with
\[
 F(1)-F(1+h)\sim 2^{1-2^{-d}}G_d\,h^{2^{-d}},
 \qquad G_d=\begin{cases}1/\sqrt2&d=2,\\ (d+1)/(2\sqrt2)&d\ge3.\end{cases}
\]
\end{theorem}
\begin{proof}
Choose unit vectors $u_1,\ldots,u_d$ with off-diagonal inner products $-1/2$ for $|i-j|=2$ and zero otherwise. The Gram matrix is positive definite. Each parity block of size $l$ has quadratic form
$\tfrac12(x_1^2+x_l^2+\sum_{j<l}(x_j-x_{j+1})^2)$.
Equivalently take $u_i=(f_i-f_{i+2})/\sqrt2$ in the span of these $d$ independent vectors in $\R^{d+2}$, with $f_i$ the standard basis. The first nonzero coefficient of a linear combination proves independence. Identify this span isometrically with $\R^d$. Set
\[
 V_0=0,\quad V_i=\sum_{j=1}^i u_j,\quad
 \epsilon=1/(4d),\quad W=V_d-\epsilon u_{d-1},\quad
 P=\operatorname{conv}\{V_0,\ldots,V_d,W\}.
\]
The simplex of the $V_i$ has nonincreasing coordinates in the $u$ basis, whereas $W$ violates the last ordering. Write $p_i(z)=u_i\cdot(z-V_{i-1})$. Summing the inner products gives $0\le p_i\le1$ on $P$. Its minimum face is $[V_{i-2},V_{i-1}]$ for $i>1$ and $\{V_0\}$ for $i=1$. Its maximum face is $[V_i,V_{i+1}]$ for $i<d$ and $[V_d,W]$ for $i=d$. Indeed all other old vertices have value $1/2$, and $0<p_i(W)<1$ for $i<d$. These faces also verify the vertex count.

\emph{Unrestricted maximum.}
Write $V=(V_0,\ldots,V_d)$. Neighbours have distance one and all other distinct pairs have distance $\sqrt2$, since a consecutive sum of $l\ge2$ vectors has squared norm $l-(l-2)$. In a vertex tuple collapse every $W$ to $V_d$. If $D$ old vertices are missing after collapse, at least $D$ pairs coincide and at least $d-2D$ pairs are neighbours. In the complete graph each coincident pair costs $\sqrt2$ relative to an all-$\sqrt2$ score and each neighbouring pair costs $\sqrt2-1$. A missing vertex can remove at most two edges from the original path. Thus the collapsed deficit is at least $\sqrt2D-2D(\sqrt2-1)=(2-\sqrt2)D$. When $D>0$ there were at most $D+1\le2D$ copies of $W$, so reversing the collapse can gain at most $2Dd\epsilon=D/2$ by the reverse triangle inequality. This is strictly below $(2-\sqrt2)D$.

If $D=0$ the only alternative to $V$ up to labels replaces $V_d$ by $W$. We have
\[
 \nabla_{V_d}S(V)\cdot u_{d-1}
 =\sum_{j=0}^{d-1}\frac{(V_d-V_j)\cdot u_{d-1}}{\|V_d-V_j\|}=G_d.
\]
The last summand is zero, the preceding two when present are $1/\sqrt2$, and earlier ones are $1/(2\sqrt2)$. The tangent inequality for the square root bounds the score change by $-G_d\epsilon+d\epsilon^2/2<0$. Joint convexity and independent decomposition into vertices now give uniqueness on all of $P^n$. Indeed every positive-weight vertex tuple in an optimal decomposition must be a permutation of $V$, forcing every factor to be a singleton. This proves the plateau.

\emph{Exact candidate.}
Set $e_i=u_{i+1}$ for $1\le i<d$ and $e_d=-u_{d-1}$. For $h>0$ put
\[
 a_0=0,\qquad a_i=\sqrt{2h+h^2+2a_{i-1}-a_{i-1}^2},\qquad
 X_0^*=V_0,\quad X_i^*=V_i+a_i e_i\quad(1\le i\le d).
\]
For small $h$ these displacements follow the indicated maximum faces, with $a_d<\epsilon$. Each consecutive squared length is $(1-a_{i-1})^2+a_i^2=(1+h)^2$ and the other pairs have slack. Hence $X^*\to V$ is feasible. By compactness and the unrestricted uniqueness, all maximizers tend to $V$ after relabelling.

\emph{Direct comparison at all scales.}
Consider a nearby feasible tuple $V+z$ and put
$\alpha_i=u_i\cdot z_{i-1}$, $\beta_i=-u_i\cdot z_i$ for $1\le i\le d$. Both are nonnegative by the supporting planes. All comparison constants below depend on the fixed dimension and polytope and are independent of the competitor and $h$. Write
\[
 z_i=b_i e_i+E_i,\quad b_i=\alpha_{i+1}\ (1\le i<d),\quad b_d\ge0,
 \qquad
 \|E_i\|\le C\beta_i,\quad \|z_0\|\le C\alpha_1 .
\]
Indeed, in a convex decomposition of $V_i+z_i$ into vertices, the mass outside the maximum face of $p_i$ is bounded by $\beta_i$ divided by the smallest positive vertex deficit. The displacement contributed on that face is a nonnegative multiple of $e_i$. For $i<d$ replacing this multiple by its full projection $\alpha_{i+1}$ changes the error by at most a constant factor. The minimum face of $p_1$ gives the last bound.

Let $\rho=\max_i\{\|z_i\|,a_i\}$ and $\Delta_i=b_i-a_i$. Thus $b_i+a_i=O(\rho)$, uniformly for fixed $d$. The first contact gives
\[
 (b_1+a_1)\Delta_1\ge\alpha_1+\beta_1 .
\]
Indeed its vector is $u_1+b_1e_1+E_1-z_0$, with $u_1\cdot(E_1-z_0)=-\alpha_1-\beta_1$. The remaining error in the squared length is $O(\rho)(\alpha_1+\beta_1)$. For $2\le i\le d$ the contact vector is
$(1-b_{i-1})u_i+b_i e_i+E_i-E_{i-1}$, where $u_i\cdot E_{i-1}=0$. Its squared length is
\[
 (1-b_{i-1})^2+b_i^2-2(1-b_{i-1})\beta_i
       +O(\rho)(\beta_i+\beta_{i-1}).
\]
Comparing with the candidate and taking $\rho$ small yields
\[
 (b_i+a_i)\Delta_i\ge (2-b_{i-1}-a_{i-1})\Delta_{i-1}
                +\beta_i-C'\rho\beta_{i-1}.
\]
Induction gives $\Delta_i\ge0$ and $\Delta_{i-1}+\beta_i\le C''\rho\Delta_i$ for $i\ge2$, with $\alpha_1+\beta_1\le C''\rho\Delta_1$ initially. Indeed $\beta_{i-1}\le\Delta_{i-1}$ at each step, so the net coefficient of $\Delta_{i-1}$ is at least one. More explicitly take $C_0$ with $b_i+a_i\le C_0\rho$ for all $i$, then take $\rho$ small enough that $C_0\rho<1/2$ and $(C_0+C^\prime)\rho<1$. The initial inequality yields $\beta_1\le C_0\rho\Delta_1$. Each new inequality gives $\Delta_{i-1}+\beta_i\le C_0\rho\Delta_i$, proving both induction hypotheses. In particular the sum of earlier excesses is bounded by $2C_0\rho\Delta_d$. The difference $V+z-X^*$ therefore equals $\Delta_d e_d$ in the last slot and zero elsewhere, up to a total error $O(\rho\Delta_d)$. The segment between the competitor and the candidate stays in a neighbourhood with all pair lengths bounded below. The score has bounded second derivatives there, whether or not the whole segment is feasible. Integration of its gradient gives
\[
 S(V+z)-S(X^*)=(-G_d+O(\rho))\Delta_d .
\]
Equality forces $\Delta_d=0$ and hence $V+z=X^*$. This proves exact global optimality for small $h>0$.

Finally $a_1\sim\sqrt{2h}$ and $a_i\sim\sqrt{2a_{i-1}}$ for $i>1$. Thus $a_d\sim2^{1-2^{-d}}h^{2^{-d}}$ and $S(V)-S(X^*)=G_d a_d+O(a_d^2)$, proving the claimed coefficient independently of the general expansion theorem.
\end{proof}

\paragraph{Depth of the example.}
Denote contact $V_{i-1}V_i$ by $i$. Each active derivative is nonpositive under the two opposite supporting planes of $p_i$, so it vanishes in the cone. Each vertex incident to two consecutive retained pairs is fixed, because the corresponding two tangent rays intersect only at zero. The first minimum face fixes $V_0$. Initially $V_d$ alone can move, along $-u_{d-1}$. With prefix $1,\ldots,i$, all original wall rows at $V_0,\ldots,V_i$ have survived since these vertices were fixed at every earlier step. At $V_i$ the possible velocities now form the ray along $u_{i+1}$ if $i<d$. It is attained by moving along that edge. Hence exactly the last contact of the prefix is deleted. At stage $d$ the contact set is empty. The initial graph is connected and $k=d=n-1$.

The calculation applies to any finite halfspace description of this hull, including a redundant one in the ambient coordinates. Indeed the active wall inequalities for a velocity are equivalent to feasibility of a short ray, since there are finitely many inactive walls. At a fixed label all active walls are retained. The calculation therefore needs the original tangent test only along the surviving prefix.

For the formal existence of such a description, homogenize the vertices as $(V_i,1)$ and $(W,1)$, where here $W$ denotes the extra vertex. Start with the zero cone. If a cone has inequalities $f(x)\ge0$ and a new generator $v$ is adjoined, eliminate $t$ from $t\ge0$ and $tf(v)\le f(x)$. Keep $f(x)\ge0$ for $f(v)\ge0$, and compare each lower bound $g(x)/g(v)$, $g(v)<0$, with each upper bound $f(x)/f(v)$, $f(v)>0$. The maximum of zero and all lower bounds witnesses sufficiency. This gives a finite system at each step. Slice the final cone at height one. Thus the depth calculation and the global comparison refer to the same convex hull.

\subsection{An exact convex error bound from the contacts}\label{sec:chain}
Take the edge directions $e_i$ in the proof of Theorem~\ref{t:family}. Keep $V_0$ fixed and write the other sites as $V_i+x_i e_i$. Put $x_0=0$ and
\[
 q_i(x)=x_i^2+(1-x_{i-1})^2-1,\qquad
 R(x)=\max_{1\le i\le d}[q_i(x)]_+ .
\]
The $i$th squared contact length is $1+q_i(x)$. Thus increasing the spacing to $1+h$ requires $q_i(x)\ge u=2h+h^2$. Reversing all inequalities gives a convex sublevel problem. Relative to the quadratic chain of \cite[Example~3.1]{BLY} and \cite[Example~4.1]{YLP}, the predecessor contributes $-2x_{i-1}+x_{i-1}^2$ instead of $-x_{i-1}$. Keeping this term gives an identity at each small $u$, including the scale factor.

\paragraph{Two extrema, one recursion.}
Fix $0<b<1$ and define
\[
 a_0=0,\qquad a_i=\sqrt{u+2a_{i-1}-a_{i-1}^2}\quad(1\le i\le d).
\]
For all sufficiently small $u>0$,
\begin{equation*}
 \max_{\substack{x\in\R^d\\ R(x)\le u}}\|x\|_\infty
 =a_d=
 \min_{\substack{x\in[0,b]^d\\ q_i(x)\ge u\ \forall i}}x_d .
\end{equation*}
Indeed all $a_i$ tend to zero and $a_i^2-a_{i-1}^2=u+2a_{i-1}(1-a_{i-1})>0$, so $0<a_1<\cdots<a_d<b$. The function $g(y)=2y-y^2$ increases on $(-\infty,1]$. On the left, $x_i^2\le u+g(x_{i-1})$ implies $|x_i|\le a_i$ inductively, even for signed $x$. On the right, $x_i^2\ge u+g(x_{i-1})$ and $x_i\ge0$ imply $x_i\ge a_i$. Both extrema are attained at $x=a$. For the geometric interpretation one can take $b<\epsilon$ small enough that all nonconsecutive pairs keep slack throughout the box for small $h$. The comparison with arbitrary motions and the maximization of $S$ use the separate proof of Theorem~\ref{t:family}.

\paragraph{Sharp exponent and constant.}
The convex system $q_i\le0$ has solution set $\{0\}$ by induction. Since $a_1=\sqrt u$ and $a_i\sim\sqrt{2a_{i-1}}$ for $i>1$,
\[
 \max_{R(x)\le u}\|x\|_\infty
 \sim 2^{\,1-2^{1-d}}u^{\,2^{-d}}\qquad(u\downarrow0).
\]
This proves the bound and its sharpness, since $R(a)=u$. Equivalence of norms preserves the exponent. The displayed constant is for the sup norm. Substitution of $u=2h+h^2$ changes the constant to $2^{1-2^{-d}}$ before multiplication by the score factor $G_d$. In particular $a_2=\sqrt{2\sqrt u}$, and $G_2a_2\sim 2^{1/4}h^{1/4}$, as in Proposition~\ref{p:trap}.

Apply \cite[Theorem~4.3]{YLP} with all $d$ functions in the nonconstant polynomial class, of degree two. The guaranteed exponent $2^{-s_{\rm Y}}$ cannot exceed $2^{-d}$, and $s_{\rm Y}\le v\le d$. Hence $s_{\rm Y}=v=d$, exactly the contact deletion depth of this family.

One can also see every block directly. In a subsystem of the $q_i\le0$, the rows tight on every solution form its longest initial prefix. Indeed, if $r$ is the first missing index, take $x_i=0$ for $i<r$ and $x_i=c\in(0,1)$ thereafter. Every selected row after the gap is strict. Given a prefix, the next row is thus singular by itself relative to that prefix. No row beyond the next can belong to a block $J_k$ of \cite[Lemma~3.1(ii)]{YLP}: its singular witness would have to contain the next row, which stays singular after removal of the later row. A singleton $J_k$ has no admissible witness. Hence each step adds the next row alone in $I_k$, fixing one more coordinate.

\paragraph{Why the initial linear system loses the depth.}
At round $j$ apply \cite[Definition~3.1]{YLP} to the linear system $-A_{E_j}z\le0$, $-B_{W_j}z\le0$. The singular pair rows are exactly $H_j$ in~\eqref{eq:delete}. A pair in $H_j\setminus E_{j+1}$ admits a transverse relative velocity, so its squared distance gains a positive quadratic term. The iteration keeps the pairs with zero \emph{relative velocity}.

In fact, a single finite system $\ell_i(z)\ge0$ of nonzero homogeneous linear forms has $v=0$ if no row is singular and $v=1$ otherwise. For a singular row $i$, Farkas' lemma expresses $-\ell_i$ as a nonnegative combination of the rows. Choose a nonnegative dependence with positive coefficient at $i$ and minimal support among such dependences. Its support $J^i$ has at least two elements, and every row in this subsystem is singular. After removing $i$ there is no nonzero nonnegative dependence: subtracting a suitable multiple would shrink the support while retaining $i$. Gordan's alternative gives strict feasibility for the remaining rows. Thus all singular rows fit into one $J_1$ with witnesses $J^i$, and all other rows belong to $\mathcal I$ in \cite[Lemma~3.1]{YLP}. The initial cone of Theorem~\ref{t:family} has singular contacts, hence $v=1$ there. The equality $v=k=d$ above concerns the quadratic chain. Which other contact systems admit such a convex representation of the optimal opening displacement?

The construction allows dimension to grow. We next keep the domain fixed and use the complete list of optimal branches for the first eight values of $n$.

\subsection{The unit square through nine sites}\label{sec:squaredepth}
We use the transition names of the companion square classification cited in Section~\ref{sec:core}. In particular, $e_6=2-\sqrt2$ is the second jump for six sites. Write $k_*(s)=\min_{X\in M_s^+} k(X)$ also in the locally constant case, where a slack configuration has depth zero by \eqref{eq:delete}.

\begin{corollary}[Deletion depth in the unit square]\label{c:squaredepth}
For $2\le n\le9$ and every $0<s<T$ in the unit square, $k_*(s)\le1$. The table gives all the cases of equality. The last column records the other interior boundaries between consecutive rows of the classification.
\[
\begin{array}{cll}
\toprule
n & s\text{ with }k_*(s)=1 & \text{Boundaries with }k_*(s)=0\\
\midrule
2,4 & \varnothing & \varnothing\\
3 & 1 & \varnothing\\
5,8 & 1/2 & \varnothing\\
6 & 1/2,\ \alpha_6,\ e_6,\ t_0 & d_6,\ \beta_6,\ \tau_6\\
7 & 1/2,\ e_7,\ \tau_7 & d_7,\ \gamma_7\\
9 & 1/3,\ \tau_9 & \varnothing\\
\bottomrule
\end{array}
\]
Every limit of global optimizers from the right has the indicated depth. In particular a fourth root or a smaller positive leading exponent for the global loss at an interior spacing in the square would require at least ten sites.
\end{corollary}
\begin{proof}
Theorems 1.1 and 9.1 of the companion classification give the global maximizing rows and the order of the loss measured from $F_n(s+)$. On a nonconstant incoming row that loss is $A h^\rho+O(h^{2\rho})$ with $A>0$. This rules out slack. Comparing with \eqref{eq:right}, two different powers with positive coefficients cannot be asymptotic to the same function. Thus $\rho=2^{-k_*(s)}$. The twelve square-root onsets give depth one and the five regular onsets give depth zero. Every interior point of a nonconstant open row has $\rho=1$. Theorem~\ref{t:right} also identifies the depth of each limit along global optimizers. On a constant right row (two or four sites, or three below one), its fixed orbit is feasible at a strictly larger spacing, hence has no contacts at $s$.
\end{proof}

At a tie the conclusion concerns the incoming orbit. At a jump it concerns the lower right limit. In particular $d_6$ and $d_7$ have depth zero, while $e_6$ has depth one. The bound leaves open how large the depth selected by global maximization can be in a fixed square as $n$ increases.

\clearpage
\subsection*{Branch selection for twelve sites in the square}
The \href{https://github.com/RunxuanMa/dyadic-separation/blob/c832b5d85923d4fb1f81e7f35125186ffb9b3976/papers/square/TwelveSites.pdf}{\emph{twelve-site classification}} supplies the global comparison and the notation $s_1<\cdots<s_{11}$ for the interior transitions. We use its coordinate formulas here to illustrate Theorems~\ref{t:right} and~\ref{t:jets}. There are two different ways in which feasible motions from a single maximizing tuple compete.

\paragraph{Sixteen choices with the same leading loss.}
At $s_1=1/3$ the four corners and eight trisection points form the unique maximizing set. Each side is a taut chain. First-order velocities have zero tangential component along its contacts, so all corners are stationary. For inward velocities $x,y\ge0$ of its two intermediate sites at scale $\sqrt h$, summing the three inequalities in the second line of~\eqref{eq:jets} gives
\[
 x^2+(x-y)^2+y^2\ge2.
\]
All eight inward derivatives of the score are equal and negative. The least possible $x+y$ is one, attained at $(1,0)$ and $(0,1)$. All $2^4$ choices are realized. Indeed, orient each side counterclockwise and take its two sites in tangential and inward coordinates to be
\[
 \big((1-t)/2,\sqrt{h+3h^2/4}\big),\quad(1-t,0),\qquad t=1/3+h,
\]
or their reflection about the perpendicular bisector. Use bit $0$ if the first site moves inward, and bit $1$ if the second does. Write $b$ for the cyclic word. Let $m$ and $q$ count unordered adjacent and opposite pairs of sides with unequal bits. With $S_b$ the resulting score,
\[
\begin{aligned}
 S_b&=F_{12}(1/3)-a_1\sqrt h+B_b h+O(h^{3/2}),\\
 a_1&=4\left(1+\sqrt2+\frac6{\sqrt{10}}+\frac3{\sqrt{13}}+\frac3{\sqrt5}\right),\\
 B_{0000}&=13+\frac{9\sqrt2}{4}-\frac{4\sqrt5}{25}+\frac{9\sqrt{10}}{50}-\frac{28\sqrt{13}}{169},\\
 B_{0000}-B_b&=m\left(\frac9{8\sqrt2}-\frac6{5\sqrt5}\right)+q\,\frac3{10\sqrt{10}}.
\end{aligned}
\]
The first derivative follows by summing the inward projections at $(1/3,0)$. By reflection the only choice-dependent terms at order $h$ are mixed derivatives between moving sites. For initial difference $z$ and velocities $u,v$ their contribution is $(z\cdot u)(z\cdot v)/\|z\|^3-u\cdot v/\|z\|$. Adjacent equal bits give $-6/(5\sqrt5)$, while the changes $01,10$ give $-3/(4\sqrt2)$ and $-3/(2\sqrt2)$ respectively. A cyclic word has equally many changes of the two types. Opposite sides give $3/(10\sqrt{10})$ for equal bits and zero otherwise. Both penalties are positive, selecting the two mirror images $0000,1111$ in one orbit.

\paragraph{Selection at the leading order.}
At $s_5$ two feasible continuations release either an interior site from a corner contact or a corner site from a wall. Their respective $\sqrt h$ losses have coefficients $11.404577$ and $19.537852$ to six decimals. The first wins until $s_6$, less than $1.05\cdot10^{-7}$ later. These values follow by writing the moving point as $p(t)+n(t)\sqrt{R(t)}$, with $p,n,R$ analytic and $R(s)=0$. Its contribution is $-\nabla_i S\cdot n(s)\sqrt{R'(s)}$. For the two-circle intersection $R=t^2-\ell^2/4$ with centre distance $\ell$ and unit normal $n$. For the wall motion $R=t^2-\ell^2$ with transverse gap $\ell$. At $s_2$ two opposite sites use the circle formula with $\ell^2=t^2+(1-\sqrt{4t^2-(1-t)^2})^2$. At $s_7$ two opposite corners use the wall formula with $\ell=w(x(t))$ from branch VIII. Summing the contributions gives $a_2=16.020252$ and $a_7=37.917213$ to six decimals.

\paragraph{Depth at an exchange.}
At $s_1,s_2,s_5,s_7$ the optimizer is unique up to symmetry and the positive square-root losses give $k=1$ by~\eqref{eq:right}. At the other seven transitions every optimizer admits an analytic feasible continuation to the right, including both branches at each of the five ties. Differentiation opens every active pair at rate at least one, so $k=0$. The same argument applies within every open row. The deletion depth of every maximizing tuple therefore equals the selected depth,
\[
 k(X)=k_*(t)=\begin{cases}
 1 & t\in\{s_1,s_2,s_5,s_7\},\\
 0 & \text{otherwise},
 \end{cases}\qquad 0<t<\sqrt{34}/15.
\]

\paragraph{The coefficients and the slopes.}
Put $\alpha=2^{-k_*(s)}$. For the winning list $X(s+h)=X+v h^\alpha+o(h^\alpha)$ the coefficient of loss equals
\[
 a=-\sum_{i<j}\frac{(X_i-X_j)\cdot(v_i-v_j)}{\|X_i-X_j\|}.
\]
In the squared-spacing normalization $v/(2s)^\alpha$ is an admissible first vector. Feasibility gives the jet by extraction. The value limit then identifies its cost with the minimum over all trace winners of least depth by Theorem~\ref{t:jets}, with the factor $(2s)^\alpha/2$ converting the ordered-pair cost to $a$. The twelve-site classification gives strict enclosures at all eleven cuts. At the five exchanges $s_3,s_6,s_8,s_9,s_{10}$ the slope increases. At $s_4,s_{11}$ the two lists coincide up to symmetry and the slope decreases. For instance the short interval following $s_5$ ends at $s_6$ with slopes approximately $-17629.2761$ and $-90.8375$. The value is continuous at every cut.

\section*{Verification and scope}
\noindent The general proofs and the square applications have separate inputs. The square addendum proves global optimality by analytic comparisons and integer interval checks. The Lean results for twelve sites take the resulting list of optimizers, its local regularity and specified geometric bounds as hypotheses.

\begingroup\small
\noindent The \href{https://github.com/RunxuanMa/dyadic-separation/tree/c832b5d85923d4fb1f81e7f35125186ffb9b3976}{companion repository} uses Lean 4.24.0 and Mathlib v4.24.0. For a finite set of labels the norm on tuples is the supremum of the site norms. The general theory accepts a set of ordered pairs without loops covering every unordered pair. Choosing one orientation per pair gives $S$. In the path construction we sum over both orientations and divide by two.

\paragraph{Reproducibility.}
The \href{https://github.com/RunxuanMa/dyadic-separation/actions/runs/52907562813}{verification workflow} starts with a fresh checkout, checks the Lean distribution against its digest and verifies the Mathlib revision. It downloads compiled external dependencies and builds every project module and the root in an empty directory. Warnings are fatal. After checking the named declarations and their dependencies, the same run replays the newly built logical declarations in a fresh Lean environment. The final check compares the module list, the numbered results and the proof index with the live report. With dependencies installed, the build, declaration audit and kernel replay can be run together using \texttt{lake env bash scripts/recheck.sh --kernel}.

\paragraph{Value, rank and release.}
Lean checks compact attainment, the feasible interval, continuity and the jump test. At zero, \texttt{trace\_zero} uses another argument for density. The trace is relatively open and closed by local constancy of the core, and the level is convex. The theorem \texttt{right\_trace\_value} covers $0\le s<T$. The two equivalences in Theorem~\ref{t:sharp} appear together in \texttt{sharp\_iff}. Lean also checks the active rank and the real counting argument of Section~\ref{sec:sharp}. It also gives the curvature bound and strict decrease above the vertex count. For strict convexity, \texttt{branch\_shape} uses an interior maximum of the difference from a chord. The advancing tangent has strictly positive second variation, ruling out an upper supporting line there. The stress alternative, support uniqueness and binomial bound use a strict interior point. The theorem \texttt{ordinary\_opening} bounds the actual maximum in the ball in ordinary spacing.

\paragraph{Components.}
The local dimension in Theorem~\ref{t:component} is the largest $m$ for which some linear image in $\R^m$ has interior, computed in every ball about the given point. The proof extends coordinates from the free subspace and uses the relative balls for the lower bound. An image with interior forces surjectivity on the span of the differences, giving the upper bound. The theorem \texttt{local\_length} bounds the length sums over every subdivision in Lemma~\ref{l:paths}. Theorem \texttt{homology\_cokernel} computes the quotient for inclusion at ordinary spacings using point chains modulo endpoint differences. For uniform survival, maximize the spacing in each component with empty core. Its maximum lies above the base level and belongs to the finite obstruction list.

\paragraph{Coefficient normalization.}
Lean uses the squared increment $u=(s+h)^2-s^2$ and the rows $2sA_e$, $2sQ_e$. Its inductive predicate \texttt{Contact.Jet} specifies the first vector and quantifies over all later vectors. To obtain the vectors in~\eqref{eq:jets}, multiply the vector at level $j$ by $(2s)^{2^{j-k}}$. At a transition the preceding factor is squared, and at level $k$ the factor is $2s$. Thus a minimum $a_{\rm sq}$ in Lean gives the ordinary coefficient $(2s)^{2^{-k}}a_{\rm sq}$. The proofs of \texttt{localCoefficient} and \texttt{finiteCoefficient} include existence of the limit and attainment. The theorem \texttt{right\_expansion} subtracts the jump before normalization. The proofs also give the depth and displacement bounds for every convergent selection of optimizers and the residual stress test at each depth.

\paragraph{Other limits.}
Lean checks the left classification through the double-zero case, the forward quadratic error, multiplier endpoints and inequivalence at finite slopes. It gives analytic continuation at a regular basis, the rank obstruction for a leading order $p<1$ and crossing parity. At zero the proofs include vertex concentration, cluster minima, decoupling and the quadratic error. The square growth bounds and the trapezoid proposition include the explicit constants above.

\paragraph{Sharp family.}
With $d\ge2$ as its sole hypothesis, \texttt{Path.all\_depths} gives the dimension, vertex count, plateau, unique orbit on $[0,1+\eta]$ and asymptotic coefficient. It uses an exact secant in the last coordinate. For the same hull \texttt{Path.realized\_depth} gives finite walls and every contact prefix. The calculation works for any exact finite halfspace representation.

\paragraph{Square application and worked coefficients.}
For Corollary~\ref{c:squaredepth}, \texttt{Square.atlas\_depth} checks the deletion count at a limiting tuple and the minimum on the trace. The formal input is the right-hand optimality of a listed chart or a differentiable branch, including the regularity data for the implicit six-site parameter. The square paper supplies this input by analytic comparisons and integer certificates. Lean uses the joint displacement of separation and sites to include constant rows. For all 17 boundary charts, \texttt{Square.root\_loss} and \texttt{Square.linear\_loss} give positive limits for the normalized loss. Both use the sum over unordered pairs. For Section~\ref{sec:workedjets}, \texttt{WorkedJets} verifies the minima and attaining vectors of the three reduced programs. The geometric reductions are given in the text. Lean also checks the nontrivial pair distances, the motion opening $OQ,TQ$ and the projection onto $(y,p)$ for six sites.

\paragraph{Twelve sites.}
In \texttt{Square.Twelve}, \texttt{classify} derives the depth, normalized feasible vector and attained positive coefficient from the closed rows and local scalar data. The theorem \texttt{singular\_iff} uses the join identities, squared-distance sum gaps and gradient intervals to identify all eleven failures of differentiability. The theorem \texttt{all\_optima} additionally uses feasibility of the five departing branches immediately to the right. Lean evaluates $a_1,a_2$ directly from coordinates. The calculations of $a_5,a_7$ use external bounds on scalar data and unscaled projections. At $s_1$ Lean verifies the reduced minimum and the second-order comparison given the score expansions. At $s_5$ it proves the strict local comparison of the two releases.

\paragraph{Scope.}
The \href{https://github.com/RunxuanMa/dyadic-separation/blob/c832b5d85923d4fb1f81e7f35125186ffb9b3976/papers/polytopes/AUDIT.md}{proof index} matches the seventeen numbered results to the Lean declarations. The appendix describes the proofs of the real algebraic assertions in Proposition~\ref{p:standard} and Corollary~\ref{c:curve}. The optional refinement by Hardt triviality is a reference to \cite{Hardt} and is unused in the verification. The illustrative counterexamples in Sections~\ref{sec:core} and~\ref{sec:powers} retain paper proofs. The equality and arc comparisons following Theorem~\ref{t:opening} and the convex comparison in Section~\ref{sec:chain} are paper arguments outside the Lean index. The general results through Theorem~\ref{t:family} are independent of the square classification.
\endgroup

\section*{Appendix. Real algebraic steps in the verification}\phantomsection
\label{app:real}
The real algebraic results used here are classical \cite{BCR}. The Lean proofs specify which parameters are preserved by elimination and what convergence means at a jump. The proof of the dyadic rate in Section~\ref{sec:powers} is independent of these steps.

\paragraph{Eliminating one real variable.}
A finite sign test for a predicate is a finite list of polynomials whose signs determine its truth value. For a commutative coefficient ring $A$, the tests in the elimination step must work simultaneously under every homomorphism $A\to\R$. In particular, the degree of a polynomial can drop at specialization.

First work over $\R$. For $p,q\ne0$ let $I(p,q)$ be the sum over distinct real roots $a$ of $p$ with $\operatorname{ord}_a q<\operatorname{ord}_a p$ of
\[
 \operatorname{sgn}(pq)(a+)-\operatorname{sgn}(pq)(a-).
\]
Give the index value zero if either polynomial is zero. At a common root of equal orders the product has even order. Thus for nonzero $p,q$ the sum $I(p,q)+I(q,p)$ telescopes to the difference of the signs of $pq$ at $+\infty$ and $-\infty$. Adding a polynomial multiple of $p$ to $q$ and multiplying $q$ by a positive scalar preserve $I(p,q)$. Factoring $p$ at a root also gives the Sturm--Tarski identity
\[
 I(p,p'q)=2\sum_{a\in\R:\,p(a)=0}\operatorname{sgn}q(a)\qquad (p\ne0).
\]
The multiplicity of $a$ enters the sign calculation as a positive factor. Each distinct root contributes once.

If $\deg q\ge\deg p$ and $b,c$ are the leading coefficients of $p,q$, respectively, replace $q$ by $b^2q-bcX^{\deg q-\deg p}p$. This lowers the formal degree and preserves the specialized index when $b$ specializes to a nonzero number. On the other branch discard the vanishing leading term of $p$. Together with reciprocity, this gives finite coefficient tests by induction. It requires no division in $A$.

For a given list, the indicator of an assigned sign is a polynomial in the sign $e\in\{-1,0,1\}$, namely $(e^2+e)/2$, $(e^2-e)/2$ or $1-e^2$. Multiplying the indicators reduces each sign count at the roots of a polynomial to the preceding queries. Set aside the identically zero specializations, whose signs are known. Form the product of the remaining polynomials. Its roots cover all their zeros. Rolle's theorem supplies a root of its derivative in each bounded complementary interval, and the two signs at infinity cover the tails. The case of a constant product needs just the tail tests. This determines all realizable sign vectors. Eliminating one coordinate at a time proves \texttt{Field.eliminate} for arbitrary finite real blocks. Applying it to the distance variables, feasible competitors and neighbourhood tests gives the two value graphs, both maximizing correspondences and the local maxima.

\paragraph{One common partition.}
A semialgebraic predicate on a line is locally constant outside the finite union of the root sets of its nonzero test polynomials. For a single-valued graph, apply this observation to preimages of intervals with rational endpoints. Outside a countable union of finite exceptional sets the function is continuous. Continuity itself is expressible by real quantifiers, so its failure, a set with empty interior, is finite.

At any point on a scalar graph some sign polynomial must vanish there without vanishing identically in the dependent variable at that parameter. Otherwise varying the dependent variable slightly would preserve every sign, contradicting uniqueness. For each polynomial and each of its successive derivatives in that variable, incidence with the graph is locally constant off a finite set. At a regular parameter, differentiate a vanishing equation up to one less than the multiplicity of the root. This gives a simple root of an equation still satisfied nearby. Continuity identifies the graph locally with the analytic implicit function. Apply this argument coordinatewise.

Theorem~\ref{t:sharp} bounds all positive-spacing local fibres uniformly. Repeatedly select their lexicographic minimum and remove it, filling empty slots by zero. Membership tests discard unused slots. A common finite refinement makes each selection and its score analytic and fixes all incidences and the three tests for local, global and right-limit optimality. The pointwise envelope identity in \texttt{Field.envelope\_partition} also covers the exceptional fibres.

\paragraph{Convergent one-sided germs.}
For a bounded semialgebraic scalar germ $f$ on the positive side the conclusion is the existence of $m\ge1$ and a real analytic $g$ at zero such that $f(u^m)=g(u)$ for all sufficiently small $u>0$. Thus $g(0)$ is the one-sided limit. It need not be the assigned value at the base point. On a sufficiently short punctured interval the incidence tests are constant and the branch is continuous. This gives a single nontrivial polynomial equation there. We allow coefficients analytic at zero and bounded degree in the dependent variable. Remove the common power of the parameter so the specialization at zero is a nonzero polynomial. Every cluster point of the root function is one of its finitely many roots. Continuity and the intermediate value theorem exclude two distinct cluster points.

Induct on the multiplicity $k$ of this limiting root. Translate the dependent variable by the analytic root of the $(k-1)$st Hasse derivative furnished by the implicit function theorem. The translated root $y(t)$ tends to zero. In its equation $Q(t,y)=\sum_i q_i(t)y^i=0$ we have $q_k(0)\ne0$, $q_{k-1}\equiv0$ near zero and $q_i(0)=0$ for $i<k$. If all the lower coefficients vanish identically near zero, factoring out $y^k$ gives $y=0$ there. Otherwise set
\[
 \frac{a}{m}=\min_{\substack{i<k\\q_i\not\equiv0}}
       \frac{\operatorname{ord}_0 q_i}{k-i},\qquad
 R(u,v)=u^{-ak} Q(u^m,u^a v),\qquad a,m\in\mathbb N_{>0}.
\]
The coefficients of $R$ extend analytically. Indeed the coefficient of $v^i$ is $u^{a(i-k)}q_i(u^m)$ and the minimum makes its order nonnegative. The polynomial $R(0,v)$ has degree $k$, zero coefficient at $k-1$ and a nonzero lower coefficient. To control the rescaled root $v=y(u^m)/u^a$, write
\[
 B(u)v^k+\sum_{i<k}R_i(u)v^i=0,\qquad
 B(u)=\sum_{i\ge k}q_i(u^m)y(u^m)^{i-k}\longrightarrow q_k(0).
\]
For $|v|\ge1$ this gives $|B(u)|\,|v|\le\sum_{i<k}|R_i(u)|$. Hence $v$ remains bounded and has a limit by the same root argument. A root of multiplicity $k$ would force $R(0,v)$ to be a multiple of $(v-b)^k$. Its penultimate coefficient forces $b=0$, contrary to the surviving lower coefficient. Multiplicity therefore drops. Composing the substitutions and undoing the translations gives convergence. Theorem \texttt{Field.value\_puiseux} applies this to $F(s\pm t)$ and to the value on the right limit set.

\paragraph{Algebraic input.}
Let $K$ be the field of real algebraic numbers. Fix an orthonormal frame in which all wall normals have coordinates in $K$ and assume that the offsets lie in $K$. Keeping the tests over $K$ makes every univariate sign locally constant at any transcendental parameter. Rational interval tests give continuity there, and the derivative incidence argument gives analyticity there. Thus the finite exceptional set for $F$ can be taken algebraic. The same sign argument applied to feasibility gives $T\in K$.

A singleton defined over $K$ must be a root of a nonzero polynomial over $K$, since otherwise all signs would persist on a neighbourhood. Apply this to $F(s)$, to the one-sided limit $L$, and to the unique finite limit, when it exists, of
\[
             \frac{F(s+\sigma u^m)-L}{u^j},\qquad u\downarrow0,
             \qquad s\in K,\quad \sigma\in\{-1,1\}.
\]
The limit conditions are real quantified formulas. This proves algebraicity of the signed leading term even when $L\ne F(s)$. The exponent and its positive loss coefficient in Theorem~\ref{t:right} come from the contact problem.

\section*{Statements and Declarations}
\noindent\textbf{Funding.} This research received no specific grant from any funding agency in the public, commercial or non-profit sectors.

\noindent\textbf{Competing interests.} The author declares no relevant financial or non-financial interests.

\noindent\textbf{Author contribution and use of artificial intelligence.} Runxuan Ma set the research direction and contributed the ideas for the investigation. The author used OpenAI's ChatGPT (Astra 6.3) to develop the mathematical derivations, draft the manuscript, write the code and perform the verification checks. The author is responsible for the contents of this article.

\noindent\textbf{Data and code availability.} The manuscript source, Lean development, audit scripts and replay logs are available at \href{https://github.com/RunxuanMa/dyadic-separation/tree/c832b5d85923d4fb1f81e7f35125186ffb9b3976}{\nolinkurl{https://github.com/RunxuanMa/dyadic-separation}} (commit \texttt{c832b5d}). The verification record there describes the scope of each check.

\end{document}